\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.01in,vmargin=0.91in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Multi-output circuit minimization is NP-complete\\under deterministic polynomial-time reductions}
\author{Daniel Berlin}
\date{24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given the full truth tables of several Boolean functions, deciding whether one circuit of at most $s$ gates
computes them all is NP-complete under deterministic polynomial-time many-one reductions. This holds even
for distinct conjunctions of unnegated inputs. From a graph on $n$ vertices we construct $m = n^{O(1)}$
outputs on $O(\log n)$ inputs. The minimum gate count is exactly $m$ plus the minimum vertex cover size.
The lower bound allows arbitrary nonmonotone intermediate functions over AND, OR, and NOT, with
unrestricted sharing, and requires no randomly chosen hard subfunction. We also prove quantitative
obstructions to several natural approaches to combining the outputs into a single function, including
addressing, recovery, and disjunction. NP-hardness for a single output remains open. The reduction and
NP-completeness theorem have been formalized in Lean.\footnote{Lean source:
\href{https://github.com/dberlin/random-agent-research/tree/main/multi-mcsp}{\nolinkurl{github.com/dberlin/random-agent-research/tree/main/multi-mcsp}}.}
\end{abstract}

\section{The cost of sharing}\label{sec:sharing}

One conjunction is easy to minimize. For several conjunctions the question is which partial products to share.
For example, on a triangle, the three outputs $x y_1 y_2$, $x y_2 y_3$ and $x y_3 y_1$ can be made with five
AND gates: compute $x y_1$ and $x y_2$, then use one gate per edge. Three outputs on a three-edge star need
just four gates. The difference is the minimum number of vertices meeting every edge.

Arpe and Manthey \cite[Lemma 3.1]{arpe-manthey} proved the corresponding identity for AND circuits given a
list of monomials. Two difficulties arise for truth-table minimization. With one variable per vertex, even
writing a single column takes exponential time. And a circuit with negations need not compute \textbf{any} of
the partial products used by the AND circuit. Ilango, Loff and Oliveira \cite[Theorem 4]{ilango-loff-oliveira}
proved NP-hardness for the full multi-output problem by a randomized reduction. We give a deterministic
reduction by encoding vertices on a smaller cube and identifying what a shared parent of several output gates
must do on that cube.

An instance of Multi-MCSP gives a function from $\{0,1\}^d$ to $\{0,1\}^m$, with $d,m \ge 1$, and a gate
budget $s \ge 0$. Three zero-terminated unary fields give $d-1,m,s$, followed by all $m \cdot 2^d$ truth-table
bits in column order. A circuit has variable inputs, binary AND and OR gates, and unary NOT gates. Each gate
costs one. Fanout is free, and any gate or input can be read as an output. Write $J$ for the minimum number of
gates computing all columns. We ask whether $J \le s$. Neither depth nor the number of uses of an intermediate
result is bounded.

\begin{theorem}\label{th:main}
Multi-output circuit minimization is NP-complete under deterministic polynomial-time many-one reductions.
Hardness holds for distinct positive conjunctions, even though the minimizing circuit is unrestricted over the
stated basis.
\end{theorem}

The reduction requests one column per edge and $A$ auxiliary columns, including the vertex labels and their
partial products. Every circuit must supply all $m=A+|E|$ columns. The cover size measures the number of gates
\textbf{beyond} those columns. It is the number of outputs, not a restriction on the gates, that distinguishes
this construction from the open case $m=1$. Section~\ref{sec:one-output} explains why computing one selected
output is a different task.

\section{Encoding a graph on a small cube}\label{sec:encoding}

Let $G=(V,E)$ be a simple graph with $n \ge 2$ vertices. Write $\tau(G)$ for its minimum vertex cover size.
Put $L=\lfloor\log_2 n\rfloor+1$. Use one guard bit $x$ and $128L$ data bits, indexed by a set $D$. A row is
written $(x,R)$, where $R \subseteq D$ lists the data bits set to one. Write $M_a (R) = [a \subseteq R]$ for
the conjunction on a support $a$.

\begin{lemma}\label{th:separation}
In deterministic polynomial time one can choose sets $S_v \subseteq D$ such that for each vertex $v$ and each
set $B$ of at most four other vertices,
\begin{equation}\label{eq:sep}
 S_v \nsubseteq \bigcup_{w \in B} S_w.
\end{equation}
\end{lemma}

\textbf{Proof.} Choose words of length $4L$ over an alphabet of size 32, taking at each step the least base-32
word agreeing with every previously chosen word in fewer than $L$ positions. A previous word excludes at most
$2^{4L} \cdot 32^{3L}$ candidates: specify $L$ matching positions and fill the rest arbitrarily. The excluded
fraction per word is at most $2^{-L}$, and $n<2^L$. A full scan uses at most $32^{4L} \le (2n)^{20}$
candidates per step.

Index the data bits by position-symbol pairs. For each vertex take the $4L$ pairs specified by its word. The
union of four other supports covers at most $4(L-1)$ of these pairs. This proves Equation~\ref{eq:sep}.
$\square$

Put $U_v=M_{S_v}$. For an edge $e=\{i,j\}$ request the column
\begin{equation}
 T_e = x U_i U_j.
\end{equation}
For $B \subseteq V$ put $R_B = \cup_{v \in B} S_v$. The useful consequence of Equation~\ref{eq:sep} is that
for $|B| \le 4$,
\begin{equation}\label{eq:test}
 T_e (1,R_B)=1 \quad \Leftrightarrow \quad e \subseteq B.
\end{equation}
In particular the row $(1,R_e)$ distinguishes $T_e$ from every other edge column. All edge columns are
pairwise incomparable under pointwise implication.

\begin{lemma}\label{th:auxiliary}
One can request $A \le 512n$ distinct auxiliary conjunctions, each supported inside one $S_v$, such that all
the $U_v$ are available after exactly $A$ AND gates. No auxiliary column is an input.
\end{lemma}

\textbf{Proof.} Divide the coordinates in order into blocks of width $L-1$, with a possibly shorter last
block. At most 256 blocks suffice. Include every subset of a block contained in some $S_v$, and every
intersection of $S_v$ with an initial sequence of whole blocks. Discard duplicates and sets of size less than
two. Each block contributes at most $2^{L-1}+n \le 2n$ candidates.

Process the remaining supports by increasing size. A within-block product splits into one variable and the
product on the remaining coordinates. A product meeting several blocks splits into its part in the last
occupied block and the preceding prefix. Both factors are inputs or already requested products. The full
supports occur as prefixes. Each requested column therefore costs just one gate, and distinct noninput columns
cannot cost less. $\square$

\section{Recovering a cover from an arbitrary circuit}\label{sec:recovering}

\begin{theorem}\label{th:identity}
For the $m=A+|E| \le 512n + |E|$ columns of Section~\ref{sec:encoding},
\begin{equation}\label{eq:identity}
 J = m + \tau(G).
\end{equation}
\end{theorem}

\textbf{Upper bound.} Compute the auxiliary columns. For each vertex $i$ of a minimum cover compute $x U_i$.
At each edge choose an endpoint in the cover and multiply its result by the other endpoint's $U_j$. This costs
one more gate per edge.

\textbf{Lower bound.} Take any circuit computing the columns. Keep the first occurrence of each different gate
function, redirecting subsequent uses to that occurrence. A gate function equal to an input can be replaced by
that input. These changes preserve acyclicity. The requested columns cost $m$ distinct gates: the guard
distinguishes edge columns from auxiliaries, and Equation~\ref{eq:test} distinguishes edges. Call every other
gate an \textbf{extra}. We extract a vertex cover using at most one vertex per extra.

For each edge look at the last gate computing $T_e$. No other edge column can be a parent. For AND and OR this
follows from incomparability; for NOT it follows by setting all bits to one. We first account for the gates
that are not AND gates.

\textbf{NOT.} Its parent computes $\neg T_e$. This cannot be an input or requested column, since it is one at
the all-zero row. It cannot feed another edge's AND gate, since it is zero at the all-one row, or another
edge's OR gate, since it is one at the all-zero row. A second NOT would produce the same column. Charge this
extra to either endpoint of $e$.

\textbf{OR.} Choose a parent $q$ true at $(1,R_e)$. We have $q \Rightarrow T_e$. No input or auxiliary column
has this property: data products ignore the guard, and the guard alone accepts $(1,\emptyset)$. Thus $q$ is an
extra. It cannot feed an OR for a different edge $f$ by Equation~\ref{eq:test}. Feeding an AND for $f$ would
give $T_f \Rightarrow q \Rightarrow T_e$. A NOT use is excluded by the preceding case. Again charge either
endpoint. These charges are private among the edge gates, regardless of other uses of the same functions.

\textbf{AND.} For an extra $q$ feeding an edge AND, let $I(q)$ be the intersection of the edges whose last AND
gate uses $q$. For each such edge $f$,
\begin{equation}\label{eq:cone}
 T_f \Rightarrow q.
\end{equation}
Consequently $q(1,R)=1$ whenever $R_f \subseteq R$. This statement concerns a whole set of rows; it does not
require $q$ to be monotone. If $I(q)$ is nonempty, choose one vertex of $I(q)$ for this extra, once for all
its uses.

Suppose an edge $e$ with last gate $p \land q$ has not been covered. Every extra parent then has empty
intersection. For either endpoint $v$ of $e$, such a parent can be forced to one by an edge omitting $v$: take
any incident use whose edge omits $v$ and apply Equation~\ref{eq:cone}. The guard can be forced by setting
$x=1$ alone.

At most one parent can be a data input or an auxiliary product, since otherwise the output would ignore $x$.
Such a parent is forced to one by a single label $w$: use its containing support for an auxiliary, or, for a
data input, a support of an endpoint containing that bit. The latter exists because the parent is true at
$(1,R_e)$. Pick $v \in e$ different from $w$ if there is such a parent; otherwise pick either endpoint.

Both parents are now forced by taking the union of at most four labels, none equal to $v$. At that row, with
$x=1$, the AND gate accepts while Equation~\ref{eq:test} says $T_e=0$. This contradiction proves that the
selected vertices cover every edge. A circuit with $s$ gates therefore yields a cover of size at most $s-m$.
This proves Equation~\ref{eq:identity}. $\square$

\section{Determinism, verification and approximation}\label{sec:determinism}

\textbf{Proof of Theorem~\ref{th:main}.} Map $(G,k)$ to the columns of Section~\ref{sec:encoding} with
threshold $m+k$, taking $0 \le k \le n$ by capping larger bounds at $n$. By Equation~\ref{eq:identity} this is
a yes instance exactly when $G$ has a cover of size at most $k$. The number of rows, including the guard, is
$2 \cdot 2^{128L} \le 2(2n)^{128}$. Even scanning every data mask and recomputing the labels for each output
bit takes deterministic polynomial time. Section~\ref{sec:execution} describes the program and its
running-time proof.

For completeness, the source of the graph can be taken to be any polynomial-time nondeterministic machine. For
a clock $t$ use a $(t+1)$-by-$(t+1)$ tableau of times and tape cells. A tile gives the cell symbol and a copy
of the state, head position, read symbol and proposed write symbol. Use a vertex for each possible position
and tile. Two vertices are compatible if their positions differ, both satisfy the initial, final and head-read
tests, their controls agree within one time, and consecutive times obey the transition and cell-update rules.
Test both directions. A clique of $(t+1)^2$ vertices chooses one tile at each position and is exactly an
accepting computation, allowing an accepting state to wait. The graph of incompatible pairs therefore has a
cover of size at most the number of vertices minus $(t+1)^2$ precisely on accepted inputs. Its order is
polynomial in $t$.

For membership, guess at most $s$ entire truth columns in gate order. For each column try all allowed
operations on earlier columns and inputs, comparing all rows for each trial. One operation with one fixed
choice of parents must work on the entire cube. Finally check that every requested column is available.
Successful choices specify an acyclic circuit, and any circuit supplies such a certificate. Since $s$ is
unary, the witness and verification time are polynomial in the full input length. $\square$

\textbf{Approximation.} On 3-regular graphs $|E|=\frac{3n}{2}$ and $\tau(G) \ge \frac{n}{2}$, so $J \le 1030
\tau(G)$. The lower-bound algorithm turns a circuit of size at most $(1+\varepsilon)J$ into a cover of size at
most $\tau(G)+\varepsilon J$. Extraction takes polynomial time: evaluate the gates on the explicit cube, group
equal columns and inspect their uses. Thus the APX-hardness of minimum vertex cover on cubic graphs
\cite{alimonti-kann} gives hardness of approximation within some constant factor greater than one. This is a
consequence of the reduction and an external theorem, not a formalized hardness claim.

\textbf{Formal statement.} \nolinkurl{Multi.multi_mcsp_np_complete} in \nolinkurl{Headline.lean} proves
Theorem~\ref{th:main}. In both parts NP is the class of languages accepted by nondeterministic one-tape Turing
machines with polynomial clocks. The target is a language of binary strings: malformed encodings are rejected.
For every source language in NP, one deterministic polynomial-time one-tape machine writes the entire reduced
instance, including the threshold. Lean proves that its columns are distinct positive conjunctions and that
the output is a yes instance exactly when the source word is accepted.

\nolinkurl{Multi.vertex_cover} proves Equation~\ref{eq:identity} at every threshold.
\nolinkurl{Multi.transfer_gap} proves the numerical no-case bound: for $|E| \le 2n$, $k \ge \frac{n}{2}$ and
positive integer $q$, a cover optimum above $\left(1+\frac{1}{q}\right)k$ forces $J >
\left(1+\frac{1}{1030q}\right)(m+k)$. The yes case follows from Equation~\ref{eq:identity}.

\section{Computing one output versus computing them all}\label{sec:one-output}

Murray and Williams \cite[Theorem 1.6]{murray-williams} proved that deterministic polynomial-time NP-hardness
of \textbf{single-output} MCSP would imply $\mathrm{EXP} \ne \mathrm{ZPP}$. Ilango, Loff and Oliveira \cite[p.
22:8]{ilango-loff-oliveira} raised the question of whether this connection extends to Multi-MCSP. The
distinction arises in the proof of \cite[Theorem 4.1]{murray-williams}.

Starting with an input of length $\ell$ to a language in NEXP, Murray and Williams pad it to obtain an
instance of a sparse language in NP. They then apply the hypothesized reduction to MCSP. Although the
resulting truth table can be exponentially long in $\ell$, an address in it has length polynomial in $\ell$.
Under the assumption $\mathrm{EXP} \subseteq \mathrm{P/poly}$, the algorithm that computes a bit of the
reduction's output has circuits of size polynomial in $\ell$. Fixing the original input leaves a circuit whose
input is the address of a truth-table entry.

For one output, the address is just a row. The circuit therefore computes the very function being minimized.
If the budget exceeds this polynomial bound, the answer is yes; otherwise one can enumerate all circuits up to
the budget in deterministic exponential time in $\ell$. This gives $\mathrm{NEXP} = \mathrm{EXP}$. If
$\mathrm{EXP} = \mathrm{ZPP}$, the circuit assumption holds and $\mathrm{EXP} \subseteq \mathrm{NP}$,
contradicting the nondeterministic time hierarchy.

For $m$ outputs, the address specifies both a row $u$ and a column $j$. The same argument bounds the size of a
circuit for $(u,j) \mapsto f_j (u)$. The budget in Multi-MCSP applies instead to a circuit for $u \mapsto (f_1
(u), \ldots, f_m (u))$. Fixing $j$ separately in $m$ copies can cost a factor of $m$. Polynomially many
outputs in the graph size can be exponentially many in the unpadded length $\ell$.

\textbf{Example.} On inputs $x_1, \ldots, x_r, y, z$, request one output for each subset $S \subseteq \{1, \ldots, r\}$:
\begin{equation}
 f_S (x,y,z) = y \land z \land \bigwedge_{i \in S} x_i.
\end{equation}
The $2^r$ outputs are distinct and none is an input, so they need at least $2^r$ gates. Exactly that many
suffice. Compute $y \land z$ for the empty set, then process nonempty sets by increasing size, computing $f_S$
from $f_{S \setminus \{i\}}$ and $x_i$ for any $i \in S$. In contrast, given the indicator vector $a$ of $S$,
the selected output is
\begin{equation}
 y \land z \land \bigwedge_{i=1}^r (\neg a_i \lor x_i),
\end{equation}
which costs at most $3r+1$ gates on the same basis.

In Theorem~\ref{th:identity} the $m$ distinct noninput columns already require $m$ gates. The decision at
budget $m+k$ turns on whether $k$ \textbf{additional} gates suffice. A small circuit for a selected entry
gives no such guarantee. Thus the compression step above does not yield $\mathrm{EXP} \ne \mathrm{ZPP}$ from
Theorem~\ref{th:main}. Whether another argument gives that implication is a separate question.

\subsection{A selector on the hard instances}

The preceding powerset example has no vertex cover hidden in its cost. We now give two obstructions on the
graph construction itself. The first has an explicit gate count. The second allows an adversary to permute the
columns, even after seeing the graph. Both use the same AND, OR and charged NOT gates as
Theorem~\ref{th:main}.

\begin{theorem}[clones]\label{th:clones}
Replace each vertex of an $n$-vertex graph $G$ by $b\ge1$ independent copies, and each of its $M$ edges by all
$b^2$ edges between the two groups. Use the construction of Section~\ref{sec:encoding} on these $n b$
vertices, with $d$ data bits and $A$ auxiliary columns. Then
\begin{equation}
 m=A+M b^2, \quad J=m+b \tau(G).
\end{equation}
Give each original edge and each auxiliary column a different $w$-bit name and each clone index a different
$r$-bit tag. The single output takes a name and two tags in addition to the original row. An edge name selects
the indicated pair of clones, using a fixed orientation of that edge. An auxiliary name requires two all-zero
tags. Unused addresses give zero. With $p=2+b(d+2r+6)$ the cost is at most
\begin{equation}
 5+M(2w+2p+6)+A(2w+4r+d+12).
\end{equation}
\end{theorem}

\textbf{Proof.} The groups wholly contained in a cover must cover $G$: otherwise two omitted clones are
adjacent. Conversely take every clone of each vertex in a cover of $G$. Theorem~\ref{th:identity} now gives
the joint optimum.

A match on $u$ bits costs at most $2+2u$ gates: start at true and conjoin signed literals. True and false each
cost two gates using the guard and its negation. A data conjunction costs at most $2+d$. For a fixed endpoint,
OR the $b$ conjunctions of a tag match with the corresponding data conjunction, starting at false. This costs
at most $p$. For an edge, conjoin two such answers, the guard and the name match. For an auxiliary, conjoin
its data test, its name match and two zero-tag tests. Accumulate the two lists separately by OR, then OR the
results. This gives the displayed bound, including the case of an empty list. \hfill $\square$

For example, take $G$ cubic, $b=n$ and the shortest name and tag lengths. The joint cost is of order $n^3$,
while the selector costs $O(n^2 \log n)$. The joint test at $m+n k$ still asks exactly whether $\tau(G)\le k$.
Its selector at that same budget accepts every sufficiently large instance. This is a polynomial-size total
truth table, not a promise about the values at unused addresses.

{\rightskip=0pt plus 1em
\textbf{Formal statements.} \nolinkurl{Multi.Clone.joint} and \nolinkurl{count} prove the joint threshold
equivalence and edge count. \nolinkurl{Multi.Clone.selector} constructs a one-output program at the displayed
bound; \nolinkurl{lookup} identifies its answer with the matching original column, or zero if none
matches.\par}

\subsection{Even arbitrary reordering can lose the cover test}

Use consecutive binary column addresses starting at zero, with zero on all unused addresses. Write $I$ for the
minimum cost of this one-output function. Here the address has just $\lceil\log_2 m\rceil$ bits.

\begin{theorem}[sparse graphs]\label{th:sparse}
Let $G$ be a labelled cubic graph on $n$ vertices. Apply Section~\ref{sec:encoding} to four disjoint copies,
numbered copy by copy. For \emph{every} ordering of the $m$ columns, uniformly in the graph and order,
\begin{equation}
 J=m+4 \tau(G), \quad I \le m+\frac{3n}{2}+o(n).
\end{equation}
Thus for $k\ge\frac{n}{2}$ even a joint no instance becomes a yes instance at budget $m+4k$, with at least
$\frac{n}{2}-o(n)$ gates to spare. Restricting to these thresholds loses no nontrivial cubic cover tests: each
vertex covers only three edges.
\end{theorem}

\textbf{Proof.} The identity follows by adding cover sizes. We specify a reference order evaluable in
$\frac{3n}{2}+o(n)$ gates and then pay for an arbitrary permutation. The circuits are nonuniform: their wiring
may depend on the graph and the order. Logarithms in the estimates are binary.

\textbf{Table lookup.} A table of $M=\Theta(n)$ words of $r=O(\log n)$ bits, indexed from zero, costs at most
\begin{equation}
 \frac{M r}{\log n} + o(n)
\end{equation}
gates. Split into blocks of $B$ addresses, with $B$ a power of two of order $(\log n)^3$. Decode the high
block indicators and low within-block indicators once, at cost $O\left(\left(\frac{M}{B}+B\right) \log
n\right)$. Group the $B$ low indicators in batches of $\ell=\lfloor\log n-6 \log \log n\rfloor$ and precompute
every subset OR in each batch by adjoining one indicator at a time. This costs
$O\left(\left\lceil\frac{B}{\ell}\right\rceil 2^\ell\right)=o(n)$. For each block and output bit, OR the
selected masks, gate by the block indicator, and OR across blocks. Including a padded last block, this takes
at most $\left\lceil\frac{M}{B}\right\rceil r \left(\left\lceil\frac{B}{\ell}\right\rceil+2\right)$ further
gates, as required. A monotone list of $M$ integers below $O(n)$ costs only $o(n)$: look up the bottom
$\lceil2 \log \log n\rceil$ bits and use interval indicators for the $O\left(\frac{n}{(\log n)^2}\right)$ runs
of the high part.

\textbf{Access to a label.} Put $N=4n$. View the base-32 words of Lemma~\ref{th:separation} as binary
integers. A difference under bitwise XOR is forbidden precisely when at least $L$ of its five-bit symbols
vanish. The full integer-order greedy scan gives a binary linear space, a lexicode property (compare
\cite{conway-sloane}). Induct on bit length, allowing any set of forbidden differences. The lower half gives a
subspace $V$. In the upper half admissibility against $V$ is invariant under translation by $V$. If there is
any admissible word, let $x$ be the first. The coset $x+V$ is internally compatible. For any admissible $y$
outside the coset, $d=x \oplus y$ was rejected in the lower half, so some $v \in V$ with $v<d$ has forbidden
difference $d \oplus v$. At the leading differing bit of $d,v$, the bit of $x$ must be zero: otherwise $y
\oplus v<x$ is admissible. Hence $x \oplus v<y$, and this coset member blocks $y$. Induction along the scan
adds exactly the coset.

In a reduced binary basis in descending pivot order, the first differing coefficient determines the leading
differing word bit. Thus the sorted words are linear functions of their binary ranks. We use just the first
$N$ words. Reversing their indices if necessary and evaluating a selected label cost only polynomially many
gates in $\log N$.

\textbf{Access to the dictionary.} Put $w=\lfloor\log N\rfloor$. Each coordinate block of width at most $w$
meets at most $\frac{w}{32}+2$ symbol positions. There are at most $256 \cdot 33^{\frac{w}{32}+2}$ local
supports, since each position contributes at most one of 32 coordinates. Their actual list can be stored
directly at cost $o(n)$, even with a polynomial factor in $\log N$.

For the nonlocal prefixes, the binary ranks below $N$ split into $O(\log N)$ aligned dyadic intervals. Their
images are affine binary spaces with nested direction spaces, since each interval frees a suffix of rank bits.
At each block boundary condition on the value of any partially exposed symbol and project to the included
symbol prefix. For a fixed projection and conditioning map the directions remain nested: intersect with the
kernel and project. Nonempty cosets are therefore disjoint or nested; discard contained copies. An included
partial symbol gives one more symbol than an excluded one. Different boundaries give distinct retained lengths
for sufficiently large $w$: consecutive whole blocks have width $w$ and a final short block has width 128,
since there are $128(w+1)$ coordinates. The first block supplies only local prefixes; later prefixes span
multiple blocks. Ignore repeated boundaries after the end.

This gives disjoint lists of affine spaces of symbol prefixes. Order them consecutively, using binary basis
coordinates within each. Subtracting offsets, evaluating these affine maps and testing the resulting
conjunction costs only a polynomial in $\log N$. This reference order is independent of $G$; it need not be
the order printed by the reduction.

\textbf{Edges and permutation.} After the dictionary, list the edges in copy order, then by increasing pair of
endpoints. Within a copy the first endpoint is monotone, and the second is a table of $\frac{3n}{2}$ words of
$\lceil\log n\rceil$ bits. Use the lookup bound once, not once per copy. Computing the copy and rank within
it, adding offsets, testing both labels and the guard, and rejecting out-of-range addresses add $o(n)$ gates.
Finally a permutation takes a lookup of $m=\Theta(n)$ words of $\lceil\log m\rceil$ bits, hence at most
$m+o(n)$ gates. This proves Theorem~\ref{th:sparse}. \hfill $\square$

In all these upper bounds one can replace the additive $o(n)$ by $O\left(\frac{n \log \log n}{\log n}\right)$.
Indeed the loss from $\ell$ in the table construction is of this order, and the other costs are no larger.

\subsection{Connected graphs and the direction of the gap}

\begin{theorem}\label{th:connected}
Given a simple cubic graph $G$ on $n>0$ vertices, one can construct in deterministic polynomial time a
connected simple cubic graph $H$ on $N=n+8a$ vertices, $a=\left\lceil\frac{n}{4}\right\rceil$, whose
Section~\ref{sec:encoding} columns satisfy, in every order,
\begin{equation}
 J=m+5a+\tau(G), \quad I\le m+\frac{3n}{2}+o(n).
\end{equation}
At the inherited budget $m+5a+k$ for $k\ge\frac{n}{2}$, the selector always fits for large $n$, with slack at
least $\frac{n}{4}-o(n)$. The joint circuit fits exactly when $\tau(G)\le k$.
\end{theorem}

\textbf{Proof.} Mark the first $a$ vertices, relabelling if necessary so that every component is met. This is
possible because each has at least four vertices. Each marked vertex $v$ chooses one incident edge, say the
one to its least neighbour. Insert two vertices $p_v,q_v$ at its end of that edge, in this order from $v$. If
both endpoints choose an edge, insert both pairs.

Between each marked vertex $v$ and its cyclic successor $v'$ place a fresh triangular prism with one matching
edge removed. Join the two exposed terminals to $q_v$ and $p_{v'}$, one to each. This restores degree three
everywhere. The cycle of prisms and inserted pairs connects all components.

Each prism needs four vertices to cover its two triangles. Four suffice even with both terminals included:
omit a nonterminal in each triangle at different matching positions. On an original edge with $2r$ inserted
vertices one needs at least $r$ internal vertices, and at least $r+1$ if both endpoints are omitted
(impossible when $r=0$). Alternating choices attain $r$ whenever an endpoint is taken. Thus a cover of $G$
extends at cost $a+4a$. Conversely, from a cover of $H$ keep its original vertices and add one endpoint of
each original edge they miss. The path bounds pay for these additions after deducting $5a$. This proves the
identity.

Give each group of eight new vertices consecutive labels. Besides one representative per original edge, there
are $12a$ edges: two local path edges, eight prism edges and two links per mark. They can be indexed by
arithmetic on $O(\log n)$ bits. In the original edge list store two extra flags indicating which endpoints to
replace by their $q$ vertices. This adds only $o(n)$ gates to the lookup cost in Theorem~\ref{th:sparse}. The
dictionary argument there applies unchanged at $N=n+8a$. \hfill $\square$

\textbf{Why a smaller budget is not enough.} We next compare graphs with the same $n,m,k$ and the same
permutation applied to their reference lists. Use the dictionary order of Theorem~\ref{th:sparse}, then the
original-edge representatives in lexicographic endpoint order, then the local edges in arithmetic order. Take
$12$ dividing $n$ and $k=\frac{n}{2}$. We call a graph yes or no according to the joint test, not the
selector.

\begin{theorem}[reversal]\label{th:reversal}
There is a fixed no graph and a family of yes graphs for each such $n$. For all but a $2^{-\Omega(n)}$
fraction of common permutations, all but a $2^{-\Omega(n)}$ fraction of these yes graphs have
\begin{equation}
 I_{\text{yes}}=m+\frac{3n}{2}+o(n), \quad I_{\text{no}}=m+o(n).
\end{equation}
In contrast $J_{\text{yes}}=m+\frac{7n}{4}$ and $J_{\text{no}}=m+2n$. Moreover, for all but a $2^{-\Omega(n)}$
fraction of the yes graphs, even their \emph{cheapest} ordering has cost $\frac{3n}{2}+o(n)$, whereas the no
graph has reference cost $o(n)$.
\end{theorem}

\textbf{Proof.} For the no graph before applying Theorem~\ref{th:connected}, take disjoint cliques on
$\{j,j+a,j+2a,j+3a\}$ for $0\le j<a$. The cover size is $\frac{3n}{4}$. Its endpoints and flags are given by
arithmetic: the four layers of first endpoints have respectively three, two, one and zero forward neighbours,
in increasing layers with the same residue. Its reference selector therefore costs $o(n)$ and every
permutation costs at most $m+o(n)$.

For the yes graphs, split each shore of a balanced bipartition into three fixed classes of $h=\frac{n}{6}$
vertices. Choose a perfect matching independently for each of the nine pairs of opposite classes. These are
$(h!)^9$ distinct labelled cubic graphs, each with cover size $\frac{n}{2}$ by a perfect matching and the
shore cover. Place one whole class among the marks. Every component meets every class, so neither family
requires relabelling. Apply Theorem~\ref{th:connected}. The joint costs follow.

Every graph and permutation pair gives a different selector: its sections recover the ordered columns. The
guard distinguishes edge columns, and Equation~\ref{eq:test} recovers the endpoints. Undoing the labelled
subdivisions recovers the graph, and all columns are distinct.

On $u=O(\log n)$ inputs the number of functions of cost at most $s=O(n)$ is bounded by
\begin{equation}
 \sum_{j=0}^s \frac{(u+j)(3(u+j)^2)^j}{j!} \le 2^{s \log n + O(n)}.
\end{equation}
Indeed, remove duplicate gate functions and label the gates arbitrarily. An automorphism fixing the inputs
preserves gate functions, so each circuit has $j!$ different labellings. Allow all predecessor pairs, even
cyclic descriptions, for the upper count. Use $j! \ge \left(\frac{j}{e}\right)^j$ and
$\left(1+\frac{u}{j}\right)^{2j}\le e^{2u}$ for $j>0$.

The logarithm of $m! (h!)^9$ is $\left(m+\frac{3n}{2}\right)\log n+O(n)$. Hence the fraction of pairs below
$m+\frac{3n}{2}-\frac{C n}{\log n}$ is at most $2^{-c n}$ for sufficiently large constant $C$ and some $c>0$.
By Markov's inequality at most a $2^{-c \frac{n}{2}}$ fraction of permutations have more than a $2^{-c
\frac{n}{2}}$ fraction of exceptional yes graphs. Counting the $m!$ permutations of the fixed no graph alone
gives its lower bound. Counting just one cheapest ordering per yes graph gives the final lower bound. The
reference orders attain the matching upper bounds. \hfill $\square$

Thus no common size threshold can separate the two classes in a typical common order, or in the reference
order. The counting argument does not efficiently produce an expensive yes graph. It does not exclude
graph-dependent thresholds or other encodings.

{\rightskip=0pt plus 1em
\textbf{Formal statements.} \nolinkurl{Multi.Lexicode.build_linear} enumerates the labels. For $m\le C 2^k$,
\nolinkurl{Multi.Lookup.binaryLookup_eventually} treats $r\le k+C$ bits, \nolinkurl{monotone_eventually} reads
monotone lists of values below $C 2^k$ in $o(2^k)$ gates, and \nolinkurl{permute_eventually} charges
$m+o(2^k)$ for reordering. All three use shortest addresses with zero padding.
\nolinkurl{binaryLookup_general_width} prices the unpadded lookup for arbitrary widths.
\nolinkurl{binaryLookup_at_length} gives $\frac{m r}{\log_2 n}+\varepsilon n$ gates for $m\le C n$ and $r\le R
\log_2 n$, with one cutoff in $n$ for fixed $C,R$ and $\varepsilon>0$. \nolinkurl{monotone_at_length} gives
$\varepsilon n$ gates for $m\le C n$ monotone entries below $C n$.
\nolinkurl{Multi.OrderReversal.fourCopies_joint} gives the joint identity for any numbering.
\nolinkurl{Multi.Prism.connect} proves the connected cubic construction and joint test. For $n=12t$,
\nolinkurl{connected_joint} and \nolinkurl{connected_tails} give the connected families' joint prices and
three lower tails. For $k=\lfloor\log_2 (2t)\rfloor\ge27$ and at most $k+16$ address bits, the cutoffs are
$B-\left\lceil\frac{27B}{k}\right\rceil$ for $B=m+18t,m,18t$ respectively, with exceptional fractions at most
$2^{-2t}$. \nolinkurl{Multi.Reference.connected_selector} proves the reference and permuted selector bounds
for Theorem~\ref{th:connected}. \nolinkurl{Multi.Prism.reference_reversal} proves Theorem~\ref{th:reversal}
for fixed packed lists. The lists are chosen before the error tolerance and common permutation; the
cheapest-order bound ranges over all listings. \nolinkurl{Multi.PrismWriter.graph_writer} constructs the
labelled graph from the adjacency matrix of any nonempty simple cubic graph by one polynomial-time one-tape
machine. \nolinkurl{reference_spec} verifies the listing for any duplicate-free dictionary order.
\nolinkurl{DictionaryOrder.cost} bounds the prescribed zero-padded affine listing by $50000U$ using clipped
monotone lookups. \nolinkurl{DictionaryOrder.writer} gives upper bounds
$\left\lfloor\frac{3n}{2}\right\rfloor+50211U+2$ for the writer's reference and
$m+\left\lfloor\frac{3n}{2}\right\rfloor+50212U+3$ for every ordering. \nolinkurl{writer_no} gives $50240U+2$
on the clique input. Here $n$ is the input vertex count, $m$ the list length, $k=\lfloor\log_2
n\rfloor\ge4096$, $12 \lceil\log_2 k\rceil\le k$ and $U$ is {\small\texttt{Reference.unitCost k}}.
\nolinkurl{DictionaryOrder.reversal} uses fixed family markings, not necessarily the writer's choices.
\nolinkurl{uniform_writer} proves uniform slack for this machine. For Theorem~\ref{th:sparse},
\nolinkurl{Multi.CopyPadded.four_copy_selector} uses raw labels $c n+v$ and one shared endpoint table. With
$k$ increased by one, the reference costs at most $\left\lfloor\frac{3n}{2}\right\rfloor+50013U$ and every
ordering at most $m$ more.\par}

\subsection{What recovering the order costs}

An encoding need not select a column at all. Suppose only that the resulting Boolean function determines the
original ordered list. We give a family on which nearly twice the joint budget is necessary. In contrast to
Theorem~\ref{th:connected}, here the scalar function is too expensive even on joint yes instances.

\begin{theorem}\label{th:ordered}
Take positive integers $B,a$ with $1024 B \le a \le 2^\ell$. Put $b=2^B$, $c=a b$, $n=2c$. Use $c$ left
vertices and $a$ blocks of $b$ right vertices. For each left vertex and each block choose one neighbour there.
Take the Section~\ref{sec:encoding} columns in every order, with $e=c a$ edges and $m=A+e$ columns.

All $b^e m!$ ordered instances have joint cost at most $m+c$. Encode each as a single Boolean function on the
same $u$ inputs, $1\le u\le m$. Allow at most $2^r$ preimages of each function. If
\begin{equation}
 B s + (6 \ell + 28)m + r \le 2 B m,
\end{equation}
at most a fraction $2^{-m}$ of the instances have encoded cost at most $s$. No restriction is placed on the
computation of the encoding or its inverse.
\end{theorem}

\textbf{Proof.} The left shore covers all edges. The guard distinguishes the auxiliary columns from the edges,
and Equation~\ref{eq:test} recovers the graph. All columns are distinct. This proves the claims about the
joint cost and population.

For integers $z,j\ge0$, $z^j\le j! 2^{z+j}$: for $z>0$ bound the power by the rising factorial $j!
\binom{z+j-1}{j}$, and the zero case is immediate. Apply this with $z=u+j$ to the sum in
Theorem~\ref{th:reversal}. The number of functions of cost at most $s$ is at most
\begin{equation}
 (s+1)(u+s)(3(u+s))^s 2^{u+2s} \le 2^{(B+2 \ell +6)(s+1)+5m}.
\end{equation}
Indeed $B A\le B \cdot 1024 c\le e$, so $2^B\le m\le2e\le2^{B+2 \ell +1}$, and $s\le2m$. Use $s+1\le2^{s+1}$
and $u+s\le3m$.

Now $2^{B(e+m)}\le b^e m! 2^{2m}$ by the same factorial inequality. Since $B m\le B e+m$, $B\le m$ and
$s+1\le3m$, our hypothesis gives
\begin{equation}
 (B+2 \ell+6)(s+1)+5m+r+m+2m \le B(e+m).
\end{equation}
Multiplying the function count by the fibre bound proves the result. \hfill $\square$

\textbf{Consequences.} Take $a=1024 B^2$, $\ell=\lceil\log_2 a\rceil$ and let $B$ grow. Then $\log_2
m=B+O(\log B)$ and $m\le J\le m+c=m+o(m)$. For a recoverable encoding put $r=0$. Except on a fraction at most
$2^{-m}$, the encoded cost exceeds
\begin{equation}
 2m - O\left(\frac{m \log \log m}{\log m}\right).
\end{equation}
The exception set may depend on the encoding. More generally, fitting even half the instances at the joint
upper budget $m+c$ requires some function to have at least $2^{(1-o(1))m \log_2 m}$ preimages. Indeed apply
Theorem~\ref{th:ordered} with $r$ the ceiling of the logarithm of the largest fibre. The same loss applies to
recovery with side information: $r$ further bits distinguish at most $2^r$ inputs per function.

The factor two is attained to leading order on this family by the ordinary selector. In the given order, store
a flag and a pair of vertex numbers for each edge position, using dummy entries for auxiliaries. By the table
lookup in Theorem~\ref{th:sparse} this costs at most $(2+o(1))m$ gates: the words have length $2 \lceil\log_2
n\rceil+1$. The two vertex numbers select the label conjunctions using $O(n \log n)$ gates by direct
comparison and disjunction. For each auxiliary column, test its actual address and its conjunction directly
and accumulate their disjunction in $O(A \log m)$ gates. Both overheads are $o(m)$ for this choice of $a$.
Gate the edge answer by the flag, the guard and address validity, and output zero at unused addresses. Its
sections recover the entire order.

The factor-two argument does not apply if one is free to forget the order. Sorting alone can identify $m!$
presentations. We next show that recovering just a set can still cost more than computing it jointly.

{\rightskip=0pt plus 1em
\textbf{Formal statements.} \nolinkurl{Multi.OrderedFamily.faithful} proves that the graph choices and
permutations give different ordered column lists. \nolinkurl{recovery} proves Theorem~\ref{th:ordered} with
the finite constants above, including the joint budget and the exceptional fraction. \nolinkurl{decoder_fibre}
gives the lossless case from a decoder on the family. For $a=1024 B^2$,
\nolinkurl{Multi.OrderedFamily.Saturation.lossless_tail} takes the cutoff $\left\lfloor2m-\frac{224m \log_2
(\log_2 m)}{\log_2 m}\right\rfloor$ and exceptional fraction $2^{-m}$. \nolinkurl{half_saturation} and
\nolinkurl{side_information} give the large fibre and side information bounds when at least half the instances
fit at $m+c$. These results allow any common scalar input set of size at most $m-1$.
\nolinkurl{shortest_selector} and \nolinkurl{sharp} prove recovery by sections and the matching $(2+o(1))m$
upper bound for the selector in the given order.\par}

\subsection{Recovering an unordered set}

Call a set of $s$ distinct noninput functions an \textbf{all-gates set} if $J=s$: every gate of a minimum
circuit must appear among the outputs. The order of the outputs carries no information here. We count sets on
named inputs, keeping the term linear in $s$ in the natural logarithm of the count. It is this term that
separates the sets from single functions.

\begin{theorem}[unordered entropy]\label{th:entropy}
For $d=o(s)$ the number of all-gates sets on $d$ inputs is at most $\exp(s \ln s+s \ln 2+o(s))$. For every
sufficiently large $s$ there is a family $\mathcal{F}_s$ of such sets, using only monotone functions on
$d=(1+o(1))\log_2 \log_2 s$ inputs, with
\begin{equation}\label{eq:entropy}
 \ln |\mathcal{F}_s|=s \ln s+s \ln 2+o(s).
\end{equation}

Encode the members of $\mathcal{F}_s$ as single Boolean functions on a common $u=o(s)$ inputs, $u\ge1$. If
each function has at most $\exp(\rho s+o(s))$ preimages, the fraction of sets whose encoding costs at most
$s+\frac{c s}{\ln s}$ is at most
\begin{equation}\label{eq:unordered-tail}
 \exp(-(1-\ln 2-c-\rho)s+o(s))
\end{equation}
for fixed $c$ and $\rho\ge0$. In particular, for lossless recovery and any fixed $c<1-\ln 2$, all but an
exponentially small fraction exceed this budget. At budget $s$, fitting a constant fraction requires a fibre
of size at least $\left(\frac{e}{2}\right)^{s-o(s)}$.
\end{theorem}

\textbf{Proof: counting single functions.} The estimate in Theorem~\ref{th:reversal} discards too much
information about the linear term. Instead choose one minimum circuit for each function. Every gate is
reachable backwards from the output, gate functions are distinct and binary gates have different parents. Let
$b$ count binary gates and $q$ count NOT gates, with $j=b+q$.

Order each binary gate's two ports and traverse the circuit depth first from the output. Expand each gate the
first time it is visited. Otherwise write a leaf pointing to an input or a completed gate, numbering gates by
completion order. An unfinished ancestor cannot be referenced, by acyclicity. The traversal tree has $b+1$
leaves. Before leaf $k$, at most $k-1$ binary gates are complete: the maximal completed subtrees are disjoint,
and each contains one more leaf than binary gates. Thus the pointers admit at most
\begin{equation}
 \prod_{k=1}^{b+1} (u+q+k-1) = \frac{(u+j)!}{(u+q-1)!}
\end{equation}
choices. This includes a tree consisting just of an input.

Removing unary nodes leaves a plane full binary tree with at most $4^b$ possible shapes (record internal nodes
and leaves in preorder, omitting the final leaf). Place chains of unary nodes above its $2b+1$ vertices in
$\binom{2b+q}{q}$ ways. There are $2^b$ choices of binary gate types, but we can also divide by $2^b$. Indeed
the tree, gate types and pointers reconstruct the ordered circuit. Two port orders giving the same description
would induce an automorphism fixing the inputs. Such an automorphism preserves gate functions and hence fixes
every gate.

Since $(u+q-1)! \ge (u-1)! q!$ and $\binom{2b+q}{q}\le\frac{(2j)^q}{q!}$, the number at cost $j$ is at most
\begin{equation}
 4^j \frac{(u+j)!}{(u-1)!} \sum_{q\ge0} \frac{(2j)^q}{(q!)^2} \le 4^j \frac{(u+j)!}{(u-1)!} \exp(2 \sqrt{2j}).
\end{equation}
The sum is bounded by the square of the exponential series at $\sqrt{2j}$. Multiply the last bound at $j=t$ by
$t+1$ to count all functions of cost at most $t$. For $u=o(t)$, Stirling's formula and $\ln \binom{t+u}{u}\le
u \ln\left(\frac{e(t+u)}{u}\right)=o(t)$ give
\begin{equation}\label{eq:scalar-count}
 \ln |\{f : \operatorname{cost}(f)\le t\}| \le t \ln t+(\ln 4-1)t+o(t).
\end{equation}
With $t=\left\lfloor s+\frac{c s}{\ln s}\right\rfloor$ the right side is $s \ln s+(\ln 4-1+c)s+o(s)$. Multiply
the count by the maximum fibre size and divide by $|\mathcal{F}_s|$ from Equation~\ref{eq:entropy} to get
Equation~\ref{eq:unordered-tail}. Conversely, if a constant fraction fits at $t=s$, the maximum fibre size is
at least $\exp((1-\ln 2)s-o(s))$. We need only the upper bound Equation~\ref{eq:scalar-count} for single
functions, not a matching lower bound.

\textbf{Counting all-gates sets from above.} Group gates by height, one plus the greatest parent height. Write
$n_0=d$ for the number of inputs, $n_1,\ldots,n_h$ for the positive layer sizes and $N_i=\sum_{k=0}^i n_k$,
with $N_{-1}=0$. Given earlier layers, at height $i$ there are at most
\begin{equation}
 2\left[\binom{N_{i-1}}{2}-\binom{N_{i-2}}{2}\right]+n_{i-1} = n_{i-1}(N_{i-1}+N_{i-2})
\end{equation}
operations: an AND or OR on an unordered pair meeting the previous layer, or a NOT on that layer. The $n_i$
operations must be distinct. Their unordered choices cost at most the $n_i$-th power of this bound divided by
$n_i !$. We can name the resulting gates canonically, for instance by sorting their truth tables. No output
choices remain.

Use $\prod_{i=1}^h N_{i-1}^{n_i} \le \frac{(d+s)!}{d!}$, comparing each factor with the next $n_i$ consecutive
integers. For each composition of $s$, the remaining product after extracting $2^s$ is bounded by
\begin{equation}
 \prod_{i=1}^h \frac{n_{i-1}^{n_i}}{n_i !} = \exp\left(\sum_{i=1}^h n_{i-1}\right) \prod_{i=1}^h \frac{e^{-n_{i-1}} n_{i-1}^{n_i}}{n_i !}.
\end{equation}
Start at $d$ and repeatedly draw a Poisson variable of mean the current value. The last product is the
probability of a specified initial history. These events are disjoint over positive compositions of $s$: no
such history can properly extend another with the same sum. Their probabilities therefore sum to at most one.
The total count is bounded by
\begin{equation}
 2^s \frac{(d+s)!}{d!} \exp(d+s) = \exp(s \ln s+s \ln 2+o(s))
\end{equation}
by Stirling as before.

\textbf{Construction for the lower bound.} We first make many named functions called atoms using a small fixed
dictionary of gates. On any small collection of atoms, every assignment will occur. We then build layers of
AND and OR gates as if the atoms were independent variables. We restrict how supports intersect so that the
final set of truth tables determines the parent relation.

For sufficiently large $s$ put
\begin{equation}
 B=\lceil\log_2 \lceil\log_2 s\rceil\rceil, \quad H=\left\lfloor\frac{\log_2 B}{8}\right\rfloor, \quad a_i=\frac{B^2}{64^i}.
\end{equation}
Let $r$ be the largest nonnegative integer with $a_r\ge2 \lceil\log_2 H\rceil$, and set $h=r+H$, $K=2^h$. Thus
$2^r\le B^{\frac{1}{3}}$ and $K\le B^{\frac{11}{24}}$. Layer zero will consist of the atoms. For it and the
first $r$ layers put
\begin{equation}
 n_i=\left\lfloor\frac{s}{2^{\lceil a_i\rceil}}\right\rfloor \quad (0\le i\le r).
\end{equation}
Since $a_r<128 \lceil\log_2 H\rceil$ and $a_{r-j}=64^j a_r$, for an absolute $\delta>0$ we have
\begin{equation}
 \frac{\delta s}{H^{128}}\le n_r\le\frac{s}{H^2}, \quad n_{r-1}\ge\frac{\delta s}{H^{8192}}, \quad \sum_{i=1}^r n_i (a_i+1)=o(s).
\end{equation}
Indeed the sum divided by $s$ is bounded by the sum of $(64^j a_r+1)2^{-64^j a_r}$ over $j\ge0$, which tends
to zero by geometric comparison.

\textbf{Realizing the atoms.} We need tests giving all patterns on any at most $2K$ atoms. For an integer
$v\ge2$ take a prime $p(v)$ just above $\binom{2K}{2}\lceil\log_2 v\rceil$ and at most twice that bound, by
Bertrand's postulate. Give the integers from zero to $v-1$ distinct polynomials over this field by using their
binary digits as coefficients. On any at most $2K$ such integers, some evaluation point gives distinct values:
each difference has at most $\lceil\log_2 v\rceil$ roots and the union of the bad points misses a field
element.

Use this construction twice, with $q=p(s)$ and $q'=p(q)$. Number the atoms from zero. Evaluate their
polynomials at $x$ in the field of size $q$, then use the resulting residues as integers for evaluation at $y$
in the field of size $q'$. A row specifies $x,y$ and a subset of at most $2K$ elements of the second field. An
atom tests membership of its final value in this subset. Choosing both points successively to separate the
specified atoms, then selecting the values to be set to one, gives the required patterns. The number of rows
satisfies
\begin{equation}
 R=q q' \sum_{j=0}^{2K} \binom{q'}{j} \le 2q(q')^{2K+1}.
\end{equation}
Here $q=\Theta(K^2 \ln s)$ and $q'=\Theta(K^2 \ln q)$, so $\ln R=\ln \ln s+O(K \ln B)=\ln \ln s+o(\ln \ln s)$.

Encode the rows by distinct middle-weight addresses on the least $d_0$ bits with
$\binom{d_0}{\left\lfloor\frac{d_0}{2}\right\rfloor}\ge R$. Add two bits $z_0,z_1$. For each atom and each
$z_j$, take the OR over its accepting rows of the conjunction of $z_j$ and all address bits set in that row.
Form each term starting with $z_j$. OR the two results to obtain the atom. Equal-weight addresses are
incomparable, so either single choice of the active $z_j$ realizes the tests. Every intermediate before the
final OR implies one particular $z_j$, whereas each atom can be true with either bit alone active. The atoms
are distinct and not inputs: they vanish when both bits are off and can be true with either one off.

Keep all distinct noninput gate functions of this construction as a fixed dictionary, redirecting duplicates
as in Theorem~\ref{th:identity}. Its size $A$ includes the $n_0$ atoms and satisfies
\begin{equation}
 A=O(n_0 R(d_0+2))=o\left(\frac{s}{\ln s}\right), \quad d=d_0+2=(1+o(1))\log_2 \log_2 s.
\end{equation}
Indeed the middle binomial coefficient lies between $\frac{2^{d_0}}{d_0+1}$ and $2^{d_0}$, and $n_0\le s
2^{-B^2}$. The leading input count is necessary even for arbitrary functions since $s\le2^{2^d}$.

\textbf{Choosing parents.} Divide the remaining $s-A-\sum_{i=1}^r n_i$ gates as evenly as possible among the
last $H$ layers, of sizes $n_{r+1},\ldots,n_h$, placing larger layers first. Now $N_i=\sum_{k=0}^i n_k$ counts
only atoms and the gates built above them. For the first layer only, use $N_{-1}=n_0$.

Start with singleton supports on the atoms. At each step of layer $i$ choose $P$ in layer $i-1$ and $Q$ from
layers zero through $i-2$ (two atoms if $i=1$). Require that no existing support meet both parent supports,
including among vertices already added in the same layer. Use AND or OR and take the union as the new support.
Cap each vertex's fanout in this construction at $D=\left\lfloor s^{\frac{1}{10h}}\right\rfloor$.

There are at most $\frac{2s}{D}$ saturated vertices. Each atom occurs in at most
$1+D+\ldots+D^h\le2s^{\frac{1}{10}}$ supports by following outgoing paths. Every support has at most $K$ atoms
by height. For fixed $P$, at most $4K^2 s^{\frac{1}{5}}$ choices of $Q$ violate the intersection condition:
choose an atom in $P$, an existing support containing it, an atom there, then a candidate containing that
atom. Both excluded counts are $o(n_0)$ since $n_0=s^{1-o(1)}$, $h=O(\ln B)$ and $\frac{D}{2^{B^2}}$ tends to
infinity. Every layer has at least $n_0$ vertices for large $s$. Thus at each step at least
\begin{equation}
 (1-o(1))n_{i-1} N_{i-2}
\end{equation}
ordered pairs are available, uniformly over the previous choices. The integer schedule, primes by trial
division, row lists, dictionary and allowed choices along any construction can all be generated in polynomial
time in $s$: the powers defining the floors can be compared as integers, and the rows and even the full cube
have size $(\ln s)^{1+o(1)}$.

\textbf{Recovering the parents.} The two parents have disjoint supports, since otherwise a singleton would
meet both. Each formal function is a read-once formula essential in every atom of its support. Indeed the
other parent can be fixed independently to one for AND or zero for OR. Any two such functions that differ
formally differ on the cube: their combined support has size at most $2K$. Thus each truth table determines
its formal function and its essential support. A new gate cannot equal an atom since its support has size at
least two. It can be true with either $z_j$ alone active, excluding both the proper dictionary intermediates
and the $z_j$ inputs. It vanishes when both are off, excluding address inputs.

Support inclusion is exactly ancestry, allowing a vertex to be its own ancestor. When adjoining a union, no
old support contains it, as that would meet both parents. Any old support contained in the union lies entirely
in one parent, hence is ancestral by induction. The converse holds by construction. In particular all supports
are distinct. Remove the fixed dictionary from the unordered set and restore the named singleton atoms. The
two maximal proper supports below each new vertex recover its parents, hence also its layer by height. A test
making one parent true and the other false identifies the gate type. We therefore recover the whole graph of
formal gates without an output order. The dictionary and new gates give $s$ distinct noninput functions
computed in $s$ gates, so $J=s$.

\textbf{Counting the resulting sets.} At most $2^{n_1} \prod_{i=1}^h n_i !$ histories yield any one set: order
each layer and choose the port order on the first layer only. Later the heights distinguish the parents. Each
gate has two choices of type. Since $n_1=o(s)$ and the Stirling errors sum to $O(h \ln s)=o(s)$, the family of
all resulting sets satisfies
\begin{equation}\label{eq:layer-count}
 \ln |\mathcal{F}_s| \ge \sum_{i=1}^h n_i \left[\ln 2+\ln N_{i-2}+\ln\left(\frac{n_{i-1}}{n_i}\right)+1\right]-o(s).
\end{equation}

Compare the bracket with $\ln 2+\ln s+1$. For $1\le i\le r$ the deficit is $O(a_i+1)$: even two layers back
the exponent is at most $4096a_i$, with only bounded rounding losses in the logarithms. The weighted loss is
$o(s)$ by the schedule. For the first two of the last $H$ layers, the bounds on $n_r,n_{r-1}$ give total loss
$O\left(\frac{s \ln H}{H}\right)=o(s)$.

Write $M$ for the smallest of the last $H$ sizes, so $M=(1+o(1))\frac{s}{H}$. For $3\le j\le H$ we have
$N_{r+j-2}\ge(j-2)M$ and consecutive sizes have ratio $1+o(1)$. The remaining loss is at most
\begin{equation}
 (M+1) \ln\left(\frac{H^{H-2}}{(H-2)!}\right) + o(s) = s+o(s),
\end{equation}
using $\ln\left(\frac{s}{M}\right)=\ln H+o(1)$ and Stirling. This cancels the $+1$ in
Equation~\ref{eq:layer-count}, since $\sum_{i=1}^h n_i=s-A$ and $A \ln s=o(s)$. This proves
Equation~\ref{eq:entropy} and completes Theorem~\ref{th:entropy}. \hfill $\square$

\textbf{Keeping the graph test.} For any Section~\ref{sec:encoding} graph $G$ on $n$ vertices with $m_G$
columns, put $s=n^3$. Append any member of $\mathcal{F}_s$ on fresh variables, extending both families to the
common cube. The resulting unordered set has
\begin{equation}
 J=s+m_G+\tau(G).
\end{equation}
Separate circuits give the upper bound. For the reverse inequality set all fresh inputs to zero. At least $s$
distinct gates, those supplying the appended outputs, now compute constants. Replace \emph{every} gate that is
semantically constant on the restricted cube by its value, even if local simplification alone would not detect
it. In the remaining gates bypass AND with one and OR with zero; an absorbing constant or a NOT of a constant
would already have made the gate constant. The graph columns are nonconstant and survive in a circuit on the
original basis without constant inputs. Apply Theorem~\ref{th:identity} to this circuit.

Thus budget $s+m_G+k$ still tests $\tau(G)\le k$. For each fixed graph the appended sets are distinguishable
by their dependence on the fresh variables. Uniformly for $0\le k\le n$, even on dense graphs,
$m_G+k=O(n^2)=o\left(\frac{s}{\ln s}\right)$. Hence Equation~\ref{eq:scalar-count} gives the same bound
Equation~\ref{eq:unordered-tail} at budget $s+m_G+k+\frac{c s}{\ln s}$ for encodings with the stated input and
fibre bounds on this family. In particular the obstruction holds even on joint yes instances. An encoding
retaining only the graph can discard the entire appended set. A decision reduction need not recover even the
graph, and may also vary its threshold. The count constrains recovery from the function, not single-output
decision reductions.

{\rightskip=0pt plus 1em
\textbf{Formal status.} \nolinkurl{Multi.UnorderedGap} (\nolinkurl{UnorderedGap.lean}) and
\nolinkurl{Multi.UnorderedGraphTest} (\nolinkurl{UnorderedGraphTest.lean}) formalize Theorem~\ref{th:entropy}
and its graph-test application \textbf{end to end}: \nolinkurl{scalar_count_log} and
\nolinkurl{allGates_count_log} prove the counting upper bounds, \nolinkurl{theorem10_lower_entropy} proves the
monotone layered-DAG family lower bound, \nolinkurl{theorem10_unordered_tail},
\nolinkurl{theorem10_lossless_gap} and \nolinkurl{theorem10_fibre_lower} prove the encoding tail, lossless
scalar gap and exponential collision-fibre bounds on $o(s)$ inputs, and
\nolinkurl{restrict_fresh_eliminates_constant_outputs}, \nolinkurl{appended_graph_joint_cost},
\nolinkurl{theorem10_graph_yes_tail_n3} and \nolinkurl{theorem10_graph_yes_lossless_gap} prove the exact joint
cost $J=s+m_G+\tau(G)$ and the lossless encoding obstruction on appended joint yes instances.\par}

\subsection{Taking the OR of the edge columns}

Can we dispense with the address by asking whether \emph{any} edge column is true? This loses neither the
graph nor, with a mask, access to individual edge columns. Nevertheless the cost can go down by a linear
amount when the minimum cover grows by one. Here only the graph varies: there is no output permutation or
appended set.

\begin{theorem}[adjacent cover levels]\label{th:adjacent}
For every sufficiently large even $n$ fix a common set of coloured vertices and positive conjunctions $U_v$ on
$O(\log n)$ data bits $X$, as constructed below. For a properly coloured simple graph $G$ use
$A=2n+O(\sqrt{n})$ fixed auxiliary columns and the edge columns $x U_v U_w$. Put
\begin{equation}
 F_G (x,X)=x \land \bigvee_{v w \in E} U_v (X) U_w (X), \quad F_G^\ast(x,X,Y)=F_G (x,X \land Y),
\end{equation}
with coordinatewise masking. Write $C$ for single-output cost. Both functions determine the labelled graph.
With $m=A+|E|$,
\begin{equation}
 J=m+\tau(G), \quad C(F_G)\le J, \quad C(F_G^\ast)\le J+O(\log n).
\end{equation}
Each edge column is a cofactor of $F_G^\ast$ obtained by fixing just $Y$.

For each integer $0\le d<\left\lfloor\frac{n}{6}\right\rfloor$ put $k=\frac{n}{2}+d$ and
\begin{equation}
 B(n,d)=\frac{3n}{2}-\frac{50}{19} \max\left(0,d-\frac{n}{25}\right).
\end{equation}
There is a connected simple cubic graph of cover size exactly $k+1$ on which both functions cost
$O(\sqrt{n}\log^2 n)$. There is a family of connected simple cubic graphs of cover size exactly $k$ on which,
except for a fraction at most $2^{-\Omega(n)}$, both costs are at least
\begin{equation}\label{eq:latin-tail}
 B(n,d)-O\left(\frac{n}{\log n}\right).
\end{equation}
All these graphs respect the same colouring. The bounds are uniform in $d$. Thus the joint answers at $m+k$
are opposite, but no common single-output threshold gives those answers for either function.
\end{theorem}

\textbf{Proof: labels.} Write $n=4r+6 \eta$ with $\eta \in \{0,1\}$. Use $r$ vertices of each colour A, B, C,
D, plus, if $\eta=1$, six more of colours A, B, C, B, C, D. Let $q$ be the least power of four with $q^2\ge
r+6$. In the $q$-by-$q$ grid indexed from zero choose $r$ cells common to all colours. Include the first two
rows and columns, possible for large $r$; we specify the remaining choice below. Give the extra vertices six
globally distinct unused cells.

For each colour $c$ use three separate copies of the Section~\ref{sec:encoding} data dictionary on $q$ names,
with full labels $P_c (a),Q_c (b),W_c (z)$. All twelve copies have disjoint inputs. For a selected cell use
\begin{equation}
 U_{c,a,b}=P_c (a) Q_c (b) W_c (a \oplus b),
\end{equation}
where $\oplus$ is binary XOR. Request the inner dictionaries, the products $P_c (a) Q_c (b)$ and the full
labels, the last two only for actual vertices. These are distinct noninputs computed in $A$ gates by
Lemma~\ref{th:auxiliary} and two gates per vertex. Each inner name occurs in at least two vertices of its
colour, even for the XOR coordinate by the two full rows. Thus each auxiliary support lies in a vertex
support, and every used bit occurs in at least two vertices.

\textbf{Separation and costs.} A label cannot be covered by two other labels of its colour. By
Equation~\ref{eq:sep} each of its three names would have to agree with one of the two corresponding names. Two
agreements with one vertex determine the whole triple. Consequently on a union of supports with at most two
vertices per colour precisely those vertices are true. In particular testing a pair of vertices with $x=1$
recovers adjacency from $F_G$. Setting $Y$ to the union for an edge kills every other edge identically and
preserves its own column. Setting $Y$ to all ones recovers $F_G$. Both truth tables have polynomial size.

This weaker separation suffices for Theorem~\ref{th:identity}. Edge incomparability and the NOT and OR charges
use only single edges and the extreme rows. In the uncovered AND case take a missing endpoint different from
the containing vertex of any data or auxiliary parent (for an input use an endpoint containing it). Each extra
parent is forced by an edge omitting that missing endpoint. The witnesses are at most two edges, or one edge
and one vertex, or fewer if the guard is a parent. Proper colouring gives at most two vertices per colour, so
their union still falsifies the edge in question. The upper construction is unchanged. This proves the joint
identity.

For a nonempty edge set orient each edge towards an endpoint in a minimum cover. For each of the $t$ nonempty
heads take the OR of the incoming tail labels and AND it with the head label. OR the results and apply the
guard. Beyond the dictionary this costs
\begin{equation}
 (|E|-t)+t+(t-1)+1=|E|+t\le|E|+\tau(G).
\end{equation}
For no edges use $x \land \neg x$. Masking adds just one AND per data bit.

In fact the labels alone require at least $2n$ gates. Deduplicate as in Theorem~\ref{th:identity}. For each
label output choose a private parent. For AND, some parent is not implied by any other label: otherwise the
union of two other supports, possibly just one, would force the output. This parent is not an input, since a
bit true at the minimal label row occurs in another label. For OR choose a parent true at that row; it implies
the label and cannot be an input. For NOT take the complement. None is another label. Two AND choices cannot
coincide since each is implied by its own label; two OR choices cannot coincide by the minimal rows. A mixed
choice would imply containment between labels, and complements are excluded from either kind by the all-one
and all-zero rows. Thus the $n$ parents are distinct from one another and from the $n$ outputs.

\textbf{Exact levels.} Use a Hamiltonian cycle in the indicated six-vertex order if present, followed by $r$
blocks ABCD. Complete it by a perfect matching. For a desired cover size $\frac{n}{2}+D$, $0\le
D\le\left\lfloor\frac{n}{6}\right\rfloor$, spend $e=\min(\eta,D)$ units on the six-vertex part. Number
positions locally from zero. If present, use matching pairs
\begin{equation}
 (0,3),(1,4),(2,5) \quad \text{for} e=0; \quad (0,2),(1,4),(3,5) \quad \text{for} e=1.
\end{equation}
The path bound in the first case and two triangles in the second give independence at most $3-e$, attained by
positions $0,2,4$ or $0,3$ respectively.

Put $D_0=D-e\le\left\lfloor\frac{2r}{3}\right\rfloor$, $t=\left\lfloor\frac{D_0}{2}\right\rfloor$, $h=D_0-2t$
and $s=r-3t-2h$. Here $s\ge0$ since $3t+2h=\left\lceil\frac{3D_0}{2}\right\rceil$. If $s=1$ replace $(t,h,s)$
by $(t-1,h+2,0)$; then $t$ before replacement is positive for large $r$. This keeps $3t+2h+s=r$ and
$2t+h=D_0$. Use the following consecutive regions.

\begin{itemize}
\item In each of $t$ groups of three blocks, split the twelve positions into consecutive triples. Match the
ends of each triple, then match the centres in pairs $(1,4),(7,10)$. The four triangles allow at most four
independent vertices; take the first of each triple.
\item In each of $h$ pairs of blocks add AC and BD within each block. Only A and D can be taken together
within a block, and adjacent doubles conflict. Take A and D in the first and B in the second, attaining three.
\item In the last $s$ blocks, if nonempty, match A to B and C to D of the next block cyclically within this
region. Since $s\ge2$ these are not cycle edges. Take A and C in each block, attaining the path bound of two
per block.
\end{itemize}

All pairs join different colours and are disjoint from the cycle edges. The displayed independent sets do not
use the last vertex of any part, so also work across boundaries and at closure. Their size is
\begin{equation}
 3\eta-e+4t+3h+2s=\frac{n}{2}-D.
\end{equation}
The complement of a maximum independent set is a minimum cover. This proves the exact level, including both
parities of $\frac{n}{2}$. We use $D=d+1$ for the cheap graph.

\textbf{Many graphs at the lower level.} We first show how to vary a suffix of $R$ blocks. Temporarily close
it into a cycle. Fix the vertices in its positions. For integers $0\le l\le\frac{4R}{25}$ and sufficiently
large $R$ there are at least $(R!)^2 \exp(-O(R))$ different matchings obtainable as follows. At the start the
suffix has an independent set consisting of all A and C vertices. At the end its closed cycle with matching
has independence \emph{strictly less} than $2R-l$. We will count matchings at an intermediate time, chosen
separately for each history.

Take four independent uniform lists of the four colours, each a permutation of its $R$ vertices. At each list
index initially match A to B and C to D. In list order switch the two pairs at that index to AC and BD. With
probability at least $\frac{1}{9}$ both initial bijections avoid the corresponding cycle pairs: each is a
uniform permutation relative to them, and the derangement fraction $\sum_{i=0}^R \frac{(-1)^i}{i!}$ is at
least $\frac{1}{3}$ for $R\ge2$ by inclusion-exclusion. Then simplicity holds throughout, since the new pairs
join opposite colours in the cyclic order. Each switch changes independence by at most one: an independent set
cannot contain both ends of both new pairs, as those four vertices contained old pairs. Delete at most one
vertex, and argue also in reverse.

Here is the probability estimate for the end, without conditioning on simplicity. Put $\delta=\frac{l}{R}$.
There are at most
\begin{equation}
 \frac{4R}{2R+l} \binom{2R+l}{2l}
\end{equation}
independent sets of size $2R-l$ on the cycle: distinguish one selected vertex, distribute the $2R+l$ omitted
vertices in positive gaps, and divide by $2R-l$. For a fixed such set let $a,b,c,f$ count its four colours in
order. The final AC and BD bijections are independent and uniform. Avoiding the selected pairs for AC has
probability zero if $a+c>R$, otherwise
\begin{equation}
 \frac{(R-a)!(R-c)!}{R!(R-a-c)!}.
\end{equation}
Indeed the $a$ images must avoid $c$ forbidden vertices. Use the same formula for BD. Set $u=1-\frac{a+c}{R}$,
$v=\frac{|a-c|}{R}$, with $u',v'$ defined from $b,f$. In the nonzero case $u+u'=\delta$ and $v+v'\le\delta$:
the cycle matches every colour to each adjacent colour, so $\max(a,c)+\max(b,f)\le R$.

Use natural logarithms and $0 \ln 0=0$. Define
\begin{equation}
 g(u)=(1+u)\ln\left(\frac{1+u}{2}\right)-u \ln u, \quad H(z)=\frac{(1+z)\ln(1+z)+(1-z)\ln(1-z)}{2}.
\end{equation}
By Stirling the log probability for AC is
\begin{equation}
 R\left[g(u)+(1+u)H\left(\frac{v}{1+u}\right)\right]+O(\log R).
\end{equation}
The error is uniform, including zero factorials. The function $g$ is concave, and $H$ is convex and increasing
on $[0,1]$ with $H(0)=0$. Thus $(1+u)H\left(\frac{v}{1+u}\right)\le H(v)$ and $H(v)+H(v')\le H(v+v')$. The log
survival probability for both pairs is at most $R\left[2g\left(\frac{\delta}{2}\right)+H(\delta)\right]+O(\log
R)$. The log count of cycle sets is at most $R W(\delta)+O(\log R)$, where
\begin{equation}
 W(z)=(2+z)\ln(2+z)-2z \ln(2z)-(2-z)\ln(2-z).
\end{equation}
Both coefficients increase on $\left[0,\frac{4}{25}\right]$: $g'(u)=\ln\left(\frac{1+u}{2u}\right)$ and
$W'(z)=\ln\left(\frac{4-z^2}{4z^2}\right)$ in the interior. At the right endpoint
\begin{equation}
 W\left(\frac{4}{25}\right)<0.907, \quad 2g\left(\frac{2}{25}\right)+H\left(\frac{4}{25}\right)< -0.913.
\end{equation}
For instance these inequalities follow by expanding $\ln x=2 \sum_{i\ge0} \frac{y^{2i+1}}{2i+1}$ at
$y=\frac{x-1}{x+1}$, bounding the tail from $i=60$ by $\frac{2|y|^{121}}{121(1-y^2)}$. A union bound therefore
gives failure probability $\exp(-\Omega(R))$ for the strict final bound. A constant fraction of the $(R!)^4$
histories satisfy both requirements.

At any chosen time $j$ after $j$ switches, the matching determines the four lists up to at most $(j!)^2
((R-j)!)^2$ choices: order the AC and BD pairs independently in the first $j$ slots and the AB and CD pairs
independently in the remainder. Even allowing all $R+1$ times, the multiplicity is at most $(R+1)(R!)^2$. This
proves the asserted matching count for \emph{any} rule choosing one time on each good history.

\textbf{Combining the levels.} Take $D=d$ and use the same six-vertex rule as before. Now put
\begin{equation}
 t=\left\lceil\frac{\max(0,25D_0-4r)}{38}\right\rceil, \quad R=r-3t, \quad l=D_0-2t.
\end{equation}
When $R$ exceeds a fixed large constant, $0\le l\le\frac{4R}{25}$. Indeed if $t>0$ then $4R-38<25l\le4R$; for
$t=0$ the claim is immediate. Use $t$ triangle groups, but match all centres at position 1 bijectively to
those at position 4 across the groups, and likewise 7 to 10, giving $(t!)^2$ choices. Neither the triangles
nor their attaining set changes. In the remaining $R$ blocks run the switching construction.

Initially the whole graph has an independent set of size $3\eta-e+4t+2R$, using A and C in the suffix. Finally
the suffix has independence at most $2R-l$ even when opened into a path: deleting its closing edge gains at
most one. The other parts still satisfy their upper bounds. Thus the whole graph reaches independence exactly
$\frac{n}{2}-d$ at some time, since a step changes it by at most one. Take the first such time. For each fixed
labelled cycle the two regions give at least $(t!)^2 (R!)^2 \exp(-O(n))$ different matchings.

If $R$ is below the required cutoff (even negative), use the original exact-level construction at $D=d$
instead. In this case $t=\frac{r}{3}+O(1)$ and $D_0=\frac{2r}{3}+O(1)$ by the ceiling formula. The original
construction has $\frac{r}{3}+O(1)$ triangle groups, so varying just their two centre bijections gives the
same leading count below.

Permute the $r$ ordinary vertices of each colour independently around the cycle, leaving any six extra
vertices fixed. A cubic graph admits at most $2n 3^n$ rooted directed Hamiltonian cycles: specify the omitted
incident edge at each vertex, then the root and direction. Given this cycle the matching is determined. Thus
the family $\mathcal{Y}$ of distinct labelled graphs satisfies
\begin{equation}\label{eq:latin-count}
 \log_2 |\mathcal{Y}| \ge (4r+2t+2R) \log_2 n-O(n) = B(n,d) \log_2 n-O(n).
\end{equation}
Indeed $\log_2 (j!)=j \log_2 n-O(n)$ uniformly for $0\le j\le n$, and $4r+2t+2R=6r-4t$. Rounding and the extra
six vertices change the coefficient by only $O(1)$, also in the cutoff case.

On $O(\log n)$ inputs Theorem~\ref{th:reversal} bounds the number of functions of cost at most $s=O(n)$ by
$2^{s \log_2 n+O(n)}$. Both scalar maps are injective by the pair test. Comparing with
Equation~\ref{eq:latin-count} at $s=B(n,d)-C_0 \frac{n}{\log_2 n}$ for a sufficiently large constant $C_0$
gives Equation~\ref{eq:latin-tail}, taking the union of the two exceptional sets. Even with the entire
labelled cycle fixed the same proof loses only $n$ in the coefficient, by omitting $(r!)^4$. Alternatively,
keeping one graph per isomorphism class costs at most a factor $n!$. Either variant still gives a linear lower
bound since $B(n,d)\ge\frac{7n}{6}$.

\textbf{Labelling the cheap graph.} It remains to compute the OR cheaply at $D=d+1$. Order the grid
recursively: split a square into sixteen equal squares by quartering both axes, visit them in a fixed order
and recurse to cells. Take the first $r$ cells, replacing $O(q)$ of them if necessary to include the two full
rows and columns. Fix this choice once for each $n$. For the moment assign the original cells to the ordinary
blocks. At the end transfer displaced cells to their replacements.

Cut the first $r$ positions into the three regions of the exact-level construction. Split each interval into
maximal whole squares of the recursion. There are $O(1)$ squares of each side $L=4^j$, since at most two
partially cut parents per interval continue to the next scale. Within a square only the low $\log_2 L$ bits of
both coordinates vary. We may assign these cells to the consecutive blocks of the square in any order.

For $L>1$ identify the low bits with a binary vector space underlying a field of size $L$, and take a
generator $\gamma$ of its multiplicative group. To recall existence, in a splitting field of $Z^L-Z$ over the
binary field the roots are distinct by differentiation and form a field by repeated squaring. Its nonzero
elements form a cyclic group: for each prime dividing their orders take an element realizing the largest such
prime power in its order and raise it to remove the other factors. The product has order the least common
multiple of all orders, which must be at least $L-1$ by the root bound for a polynomial. Fix a binary basis,
so field addition is XOR.

List low coordinate pairs
\begin{equation}
 (\gamma^i,z \gamma^i), \quad i=0,\ldots,L-2,
\end{equation}
in that order for each field element $z$ in turn, then the $L$ pairs with first coordinate zero. These exhaust
the square. Away from the last pair of each run and the zero row, the successor multiplies both low
coordinates and hence their XOR by $\gamma$. Since $3$ divides $L-1$, the block position modulo three in these
runs depends only on the first low coordinate and the fixed starting offset of the square.

Apart from $O(L)$ edges per square, every edge has one of a constant number of descriptions: fixed endpoint
colours in the same block or in consecutive blocks, optionally restricted by the source block modulo three.
Indeed the twelve-position pattern repeats every three blocks, the diamond chords are internal and the suffix
matching goes to the next block except at wraparound. Treat region and square crossings, run ends, zero rows,
singleton squares and the extra six vertices directly. In each remaining description the first low coordinate
alone can select valid sources, including exclusion of the run ends for successor edges.

\textbf{Counting active edges.} For one description let $a,b$ denote low coordinates in its square. Both
endpoints' first names depend only on $a$, their second names only on $b$, and their third names only on $a
\oplus b$, since the high bits are fixed. Multiply corresponding pairs of dictionary bits, including the
source restriction in the first array, to obtain Boolean arrays $f,g,h$ of length $L$. The active edge count
for this description is
\begin{equation}
 \sum_{a,b} f(a)g(b)h(a \oplus b) = \frac{1}{L} \sum_\lambda \hat{f}(\lambda) \hat{g}(\lambda) \hat{h}(\lambda),
\end{equation}
where $\hat{f}(\lambda)=\sum_a (-1)^{\lambda \cdot a} f(a)$ uses the binary dot product. Expanding gives the
identity: the sum of signs over $\lambda$ is $L$ at zero and cancels in pairs elsewhere. Compute each
transform by replacing pairs by their sum and difference along each binary coordinate in turn. This takes $O(L
\log L)$ additions or subtractions. All intermediate integers, including products and sums, have $O(\log L)$
bits; the division is an exact shift. On the charged basis a ripple carry uses a constant number of gates per
bit and schoolbook multiplication a quadratic number in the bit length. Thus each square costs $O(L \log^2 L)$
for $L>1$.

Sum the counts, testing positivity and applying the guard. Over all scales the cost is $O(q \log^2 q)$,
including adding the $O(q)$ direct terms with $O(\log n)$-bit accumulators. For each edge incident with a
displaced cell subtract its old contribution and add its actual one, once per edge. There are only $O(q)$ such
edges by cubicity, and the inner arrays include even unused names. This corrects the count without disturbing
the square computations. Since $q=\Theta(\sqrt{n})$, and masking adds only $O(\log n)$, this proves both upper
bounds. \hfill $\square$

\textbf{Other edge statistics.} More generally, fix for each $n,d$ an encoding of these graphs by Boolean
functions on a common $u=O(\log n)$ inputs, $u\ge1$. Suppose each function has at most $2^{\rho n \log_2 n}$
preimages in $\mathcal{Y}$, for fixed $\rho\ge0$. Then Equation~\ref{eq:latin-tail} holds for this encoding
with $B(n,d)$ replaced by $B(n,d)-\rho n$, simply by multiplying the function count by the fibre bound. The
exceptional graphs may depend on the encoding.

Here is a class for which the cheap graph still costs $o(n)$. On each input generate $p$ Boolean probes of
every vertex, each of the form
\begin{equation}
 L_c (a) M_c (b) N_c (a \oplus b)
\end{equation}
with its own arrays for each colour. Use the histogram of pairs of endpoint probe strings over the edges,
followed by Boolean processing. Endpoints may be ordered by a fixed colour convention, counted in both
directions or treated as unordered, not oriented by arbitrary additional edge data. Assume that generating all
arrays and final processing together cost $o(n)$ gates on the cheap graph, and that
\begin{equation}
 4^p \sqrt{n} \log^2 n=o(n).
\end{equation}
In particular $p\le\left(\frac{1}{4}-\varepsilon\right)\log_2 n$ suffices for any fixed $\varepsilon>0$ with
the same processing assumption.

For each subset of the $2p$ endpoint bits count the edges on which all selected bits are one. Taking products
within each coordinate gives the same three-array calculation for each fixed colour pair, with endpoints
exchanged if necessary. Forming arrays costs $O((p+1)q)$ per subset, and $p=O(\log n)$. These counts sum
histogram entries over supersets. For each bit in turn subtract the entry with that bit added from every entry
missing it, undoing the summation in $O(p 4^p \log n)$ gates. Unordered bins can be combined after this
calculation. Thus the whole cost is $o(n)$.

In particular, if the function determines the graph, this class cannot preserve the joint decision by a common
threshold, even allowing thresholds with range $o(n)$ for fixed $n,d$. Indeed any successful thresholds must
accept an expensive yes graph and reject the cheap no graph, so their range is at least $B(n,d)-\rho n-o(n)$
under the stated fibre bound. This says nothing against unrestricted graph-dependent thresholds or encodings
outside the class.

{\rightskip=0pt plus 1em
\textbf{Formal status.} Lean verifies Theorem~\ref{th:adjacent} through uniform reversal
(\nolinkurl{theorem_11_asymptotic}). On $2p$ bits, \nolinkurl{Histogram.endpoint_inversion} counts $p 4^p$
updates; \nolinkurl{edge_histogram_fits} charges $p 4^p (12k+2)$ gates.
\nolinkurl{AdjacentReversal/ProbeCounts.lean} covers lists and masked XOR squares, including empty
conjunctions. \nolinkurl{joint_probe_histogram_fits} combines squares with signed corrections modulo $2^k$
before one inversion. For $D$ displacements, $X$ exceptions, $p \le k$, sides $2^{d_j}$ with $3d_j+1 \le k$
and fewer than $2^k$ records, \nolinkurl{jointProbeCost_le} gives $100 \cdot 4^p \left(1+2D+X+\sum_j
2^{d_j}\right)(k+1)^2$ gates given arrays and at most two gates per direct probe bit.\par}

\nolinkurl{theorem_11_probe_graph} constructs the cover for $m\ge2$, $4 \cdot 4^m\le r\le4^{2m}-6$. It fixes
cells before the level and the graph before the arrays and colour convention. For $k\ge6m+4$, $p\le k$ and
$a=1,2$ directions, exact bins cost $\le100 \cdot 4^p (1+6396a \cdot 4^m)(k+1)^2$ gates plus generation and
postprocessing. \nolinkurl{theorem_11_unordered_probe_graph} uses one direction and adds at most
$\binom{2^p}{2}(11k+2)$ gates, reusing equal-label bins. For every even $n\ge1100$,
\nolinkurl{Histogram.histogram_construction} chooses the cells, then for each $d<\frac{n}{6}$ a single graph
for all three histogram conventions. \nolinkurl{Histogram.theorem_11_histogram_transfer} proves the full
$o(n)$ budget above on growing even sizes; \nolinkurl{Histogram.probeScale_of_log_gap} gives the quarter-log
case. \nolinkurl{bounded_fibre_tail} and \nolinkurl{Histogram.theorem_11_histogram_range} give the
bounded-fibre tail and threshold spread. \nolinkurl{Histogram.theorem_11_no_narrow} excludes sublinear span
under injectivity on the yes family. \nolinkurl{adjacent_variant_tail} proves both scalar tails together for
the fixed labelled cycle and for any representative subfamily, losing $n$ in the coefficient.

\subsection{A decision test without recovery}

The preceding counting arguments assume that very few graphs give the same function. A decision reduction need
not satisfy this assumption. We now force many different outputs from the \emph{answers alone}, under
restrictions on how the table is produced.

\begin{theorem}[adaptive tests]\label{th:adaptive}
Use the coloured vertices and range of $d$ of Theorem~\ref{th:adjacent} and test cover size at most
$\frac{n}{2}+d$. Put $b=2\left(r-\left\lceil3\frac{d-\min(\eta,d)}{2}\right\rceil\right)=\frac{n}{2}-3d+O(1)$.
For $b\ge4$ there is a family of connected properly coloured simple cubic graphs indexed by $b$ independent
bits, with yes and no instances exactly the even and odd strings, respectively. Let $Y$ be a string of $M\ge1$
output bits. Each bit may use a different adaptive tree of at most $p$ queries, each query an OR of literals
of the $b$ bits and constants. This includes arbitrary evaluations of $F_G$ or $F_G^\ast$, with the next
evaluation depending on the previous replies.

For any collection of $K\ge1$ strings let $A$ be the event that $Y$ belongs to the collection. For $1\le p\le b$,
\begin{equation}\label{eq:query-bias}
 |\Pr_{\text{even}}(A)-\Pr_{\text{odd}}(A)| \le \frac{16p \log_2 \left(2K \frac{b}{p}\right)+9p+8\log_2 M}{b} .
\end{equation}
In particular when $p+\log M=o(b)$, separating the parities requires $2^{\Omega\left(\frac{b}{p}\right)}$
different strings on each parity. This order of the logarithm is sharp: output the parities of consecutive
groups of at most $p$ bits. Individual switches can be read by the pair test of Theorem~\ref{th:adjacent}.
\end{theorem}

\textbf{The graphs.} With $r,\eta$ as before put $e=\min(\eta,d)$, $D=d-e$,
$t=\left\lfloor\frac{D}{2}\right\rfloor$, $h=D-2t$, $R=r-3t-2h$ and $b=2R$. Use a circular ladder of $b$
rungs, alternating the ordered colour pairs AB and CD. Between successive rungs, including at closure, put the
parallel or crossed perfect matching according to the corresponding bit. Replace one B--A rung edge by a path
from B to A whose internal vertices are the six-vertex part if present (with parameter $e$), then $t$ triangle
groups and $h$ diamond pairs, with the internal matching edges of Theorem~\ref{th:adjacent}. With no internal
vertices just keep the rung. All joins respect the colouring, and all vertices have degree three. Use the
ordinary labels bijectively within each colour and the six extra labels for the optional part.

Even without the designated edge, taking both its ends in an independent set empties both neighbouring rungs,
leaving at most $b-1$ vertices on the ladder. Taking one on every rung is possible just for even parity: the
selected side changes at every parallel step and no crossed step. In this case omit B and take A on the
designated rung. For odd parity omit that rung altogether and take one vertex on each remaining rung. The
inserted parts attain their separate maxima omitting their last vertices. Thus the independence number is
\begin{equation}
 b+3\eta-e+4t+3h-[\text{odd parity}] = \frac{n}{2}-d-[\text{odd parity}].
\end{equation}
Each possible edge is fixed or controlled by one literal. On fixing the inputs, the edge OR, masked or not, is
therefore a query of the stated kind.

\textbf{Proof of Equation~\ref{eq:query-bias}.} Read literals of each query in a fixed order up to the first
true one, consulting previously inspected positions for free. Even with arbitrary initial pins and independent
fair remaining bits, each query reads at most a geometric number of new bits with success probability
$\frac{1}{2}$, in stochastic order. Its exponential moment at base $2^{\frac{1}{4}}$ is at most
$\frac{2^{\frac{1}{4}}}{2-2^{\frac{1}{4}}}<\frac{3}{2}$. Iterating conditionally gives $\mathbb{E}
2^{\frac{\ell}{4}}\le\left(\frac{3}{2}\right)^p$ for the new reads $\ell$ of a whole row.

Fix a proposed string $y$. Process rows in order. Under uniform completion of just the bits inspected, compute
the probability of the claimed row answer. If it exceeds $\frac{1}{2}$, skip this row without imposing a
condition. Otherwise evaluate the row and stop with failure if the claim is false. No running time bound on
this procedure is needed. At an evaluation, Cauchy--Schwarz and concavity give
\begin{equation}
 \mathbb{E} \left[1_{\{\text{correct}\}} 2^{\frac{\ell}{8p}}\right] \le \sqrt{\frac{1}{2} \left(\mathbb{E} 2^{\frac{\ell}{4}}\right)^{\frac{1}{p}}} \le \sqrt{\frac{3}{4}}.
\end{equation}
The unexamined bits are still independent fair bits at each node of this fixed-$y$ procedure. In particular no
conditioning on skipped claims is allowed. Multiply the estimates down the tree. If $L$ denotes the number
read when supplied the actual output, then under uniform input
\begin{equation}\label{eq:read-tail}
 \Pr[Y=y, L\ge a] \le 2^{-\frac{a}{8p}} .
\end{equation}
Indeed on this event the fixed-$y$ procedure never fails.

Stop the actual-output procedure after the first \emph{completed} row bringing its count to at least $a>0$, or
at the end. Its cost is at most $a+W$, where $W$ is the maximum number read by any row starting from scratch
on the same input. This comparison uses the fixed literal orders. By the moment bound and Jensen,
\begin{equation}
 \mathbb{E} W \le 4\left(\log_2 M + p \log_2 \left(\frac{3}{2}\right)\right).
\end{equation}
Pair a uniform even input with its neighbour at a uniformly chosen bit $i$. Suppose the even input is accepted
with $L<a$ and the odd one is rejected. At least one stopped procedure reads $i$. Until a read of $i$ or the
first row with different answers, the two procedures have the same history, and neither has stopped early. At
that row at least one claimed answer has probability at most one half. Its evaluation must read $i$ to
distinguish the two inputs, even if the count passes $a$ during the row.

Each inspected position pays for at most one incident edge. Dividing the sum of stopped costs over the cube by
$b 2^{b-1}$ and using Equation~\ref{eq:read-tail} for the other accepted even inputs bounds the difference by
\begin{equation}
 2K 2^{-\frac{a}{8p}} + 2\frac{a+\mathbb{E} W}{b}.
\end{equation}
Interchange the parities and take $a=8p \log_2 \left(2K \frac{b}{p}\right)$. This proves
Equation~\ref{eq:query-bias}. \hfill $\square$

\textbf{Single-output budgets.} Let the output consist of a scalar table on $1\le u=O(\log n)$ inputs and
optionally $v=O(\log n)$ binary budget bits, each bit produced as above. A fixed budget need not be included.
There are at most
\begin{equation}\label{eq:small-table}
 2^v (s+1)(u+s)(3(u+s)^2)^s
\end{equation}
outputs with scalar cost at most $s$: describe the gate types, parent indices and output. If the decision is
correct, accept just the yes outputs of cost at most $s$. This event has zero odd probability. For $b$ linear
in $n$ and $p\le n^{1-\varepsilon}$ with fixed $\varepsilon>0$, Equation~\ref{eq:query-bias} and
Equation~\ref{eq:small-table} force a positive fraction of even strings to have cost, and hence budget, at
least $c \frac{b}{p \log n}$ for a sufficiently small absolute $c>0$. More generally when all budgets are
$o\left(\frac{b}{p \log n}\right)$ the success probability on uniform switches is at most $\frac{1}{2}+o(1)$,
even with random coins: apply the bound for each fixed seed to its accepted outputs and average.

For a common budget, \emph{every} no graph in the domain of an exact reduction must therefore have cost above
this lower bound. The cheap graph of Theorem~\ref{th:adjacent} need not itself be a ladder. Suppose a circuit
generating a scalar bit on all the coloured cubic graphs uses $a$ ordinary gates and at most $p$ evaluations
of the edge OR or its masked version, with query arguments computed by the circuit. On that no graph the cost
is at most $a+O(p \sqrt{n} \log^2 n)$ by substitution. Hence no such common budget works if
\begin{equation}
 a=o\left(\frac{b}{p \log n}\right), \quad p=o\left(\frac{n^{\frac{1}{4}}}{\log^{\frac{3}{2}}n}\right)
\end{equation}
and $b$ is linear. The same contradiction holds for budgets of range $o\left(\frac{b}{p \log n}\right)$ when
their bits also obey the query bound. Without some restriction, the budget itself could encode the answer.

\textbf{Constant-depth maps.} Suppose all output bits are computed from adjacency by polynomial-size depth-$D$
circuits of unbounded fan-in AND and OR with literal negations, for fixed $D\ge1$. Equality to one string has
depth at most $D+1$: substitute the edge literals, dualize complemented bits and conjoin. Its size is
polynomial even after unfolding, since depth is fixed. The parity correlation estimate of H\aa{}stad
\cite[Corollary 3.2]{hastad} applies in the linear-switch regime. For a bound valid also at small $b$, Rossman
\cite[Proposition 17 and Theorem 19]{rossman} gives a decision tree with at most $20 \cdot 2^{(1-p)b}$ leaves
for $p\ge\frac{c_D}{\log^D n}$, where the constant includes the size bound. Leaves missing a bit have zero
correlation by pairing; each remaining leaf contributes at most $2^{-b}$. The absolute correlation equals the
absolute difference of conditional probabilities. Thus summing over $K$ disjoint outputs gives
\begin{equation}
 20 K 2^{-c_D \frac{b}{\log^D n}}.
\end{equation}
The prefactor matters: eight clauses excluding the odd words recognize even parity exactly on four switches.
For linear $b$ it is absorbed into the exponential. A correct map has scalar cost and budget at least $c
\frac{b}{\log^{D+1}n}$ except on a $2^{-\Omega\left(\frac{b}{\log^D n}\right)}$ fraction of each parity, for
sufficiently small fixed $c>0$. Indeed the cheap accepting outputs number $2^{O\left(c \frac{b}{\log^D
n}\right)+O(\log n)}$ by the circuit count above and occur only on even inputs. A small budget on an even
input forces cheapness. Transfer this budget exception to odd inputs by testing equality to each small budget
alone; there are polynomially many. On odd inputs cost exceeds budget. For randomized maps with all budgets
below the cutoff, the same count bounds the acceptance bias for each fixed seed, hence also the advantage
after averaging over independent seeds.

\textbf{Uniform consequence.} Suppose the deterministic map is computable in polynomial time and correct for
all sufficiently large $n=2^j$ at $d=0$. Use $u=O(\log n)$, fixed depth in the constant-depth model, and $p\le
n^{1-\varepsilon}$ for fixed $\varepsilon>0$ in the adaptive model. With common budgets either model would
give a language in $\mathrm{E}$ requiring $2^{\Omega(m)}$ gates at every sufficiently large input length $m$.
Indeed set $j=\left\lfloor\frac{m}{L}\right\rfloor$ for a fixed integer $L$ large enough that $u\le m$. Use a
specified one-switch no graph and compute its table in time $2^{O(m)}$. On an $m$-bit input return the bit
addressed by its first $u$ bits. Identifying the dummy inputs with the first input cannot increase circuit
size. The exponential lower bound follows from the common budget. Compare the hardness consequences in
\cite{murray-williams}; here only the stated graph test is used.

For variable budgets in the adaptive model the same conclusion holds if the budget trees can be followed in
polynomial time, including listing their query literals. Force every budget bit in turn: at each nonconstant
OR fix one available literal true and follow that branch. This fixes at most $p v=o(b)$ switches. On the
remaining cube the budget is constant and the query argument applies again, interchanging parities if needed.
Complete to any odd string to obtain the required no graph.

Even without descriptions of the budget trees it suffices that each budget bit uses $O(\log n)$ queries, while
the table may still use $p\le n^{1-\varepsilon}$. Some even string with large budget has every budget row
readable from scratch with at most $k=O(\log n)$ inspected bits, by the geometric moment bound and a union
bound. The highest set bit alone certifies at least half that budget on fixing at most $k$ switches. A
polynomial-size list hits every such fixing with odd parity. To see this, in a binary field of size $Q$ the
least power of two above $b 2^{k+1}$, enumerate all $z$ and all binary linear forms $\lambda$ and use the
strings
\begin{equation}
 (\lambda(z^i))_{0\le i<b}.
\end{equation}
The chosen monomials and the sum of all $b$ monomials are linearly independent as polynomials since $k<b$. The
nonzero binary combinations exclude fewer than $Q$ field elements by the root bound. At any remaining element
the evaluations are independent, so some form realizes the required bits and parity. A field presentation can
be found in polynomial time by trial division of candidate binary polynomials of degree $\log_2 Q$. Choose the
odd list member giving the largest budget. This again gives an explicit hard table, conditionally on the
reduction.

{\rightskip=0pt plus 1em
\nolinkurl{Multi.QueryTail.per_string_tail}, \nolinkurl{meanWidth_le} and \nolinkurl{adaptive_query_bias}
formalize the adaptive OR-of-literals query model, Equation~\ref{eq:read-tail} and the full stopped-edge bias
inequality (building on \nolinkurl{Multi.ParityEdges.query_bias}). \nolinkurl{Multi.TwistedLadder}
(\nolinkurl{TwistedLadder.lean}) formalizes the twisted-ladder graph family end to end:
\nolinkurl{twistedLadder_simple_cubic}, \nolinkurl{twistedLadder_proper_coloring},
\nolinkurl{twistedLadder_connected}, \nolinkurl{twistedLadder_indep_num},
\nolinkurl{twistedLadder_vertex_cover}, \nolinkurl{twistedLadder_edge_or_is_literal_or},
\nolinkurl{twistedLadder_masked_edge_or_is_literal_or} and \nolinkurl{theorem12_adaptive_ladder_bias}.
\nolinkurl{Multi.LadderConsequences} (\nolinkurl{LadderConsequences.lean}) formalizes the single-output budget
counting bound (\nolinkurl{small_table_count}, \nolinkurl{small_encoded_output_count}), the adaptive
budget-fraction and randomized-coin advantage bounds (\nolinkurl{adaptive_budget_fraction_lower},
\nolinkurl{ladder_budget_fraction_lower}, \nolinkurl{adaptive_randomized_advantage}), and the finite-field
hitting list for $O(\log n)$-query budget bits (\nolinkurl{gf2_hitting_list}).
\nolinkurl{Multi.BudgetPins.common_budget_edge} proves that $v$ adaptive budget trees can be made constant by
fixing at most $p v$ switches. If $p v < b$, flipping any remaining switch gives the opposite parity at that
same budget. For table depth $p$ and budget depth $q$ with $1\le p\le b-q v$, \nolinkurl{forced_scalar_cost}
gives $b-q v\le113p t(s+1)$ for the forced budget $s$ whenever $u\le t$ and $b\le2^t$, and an odd completion
whose scalar table costs more than $s$.\par}

Under the single-output parity estimate \nolinkurl{DepthDecay}, \nolinkurl{Multi.DepthLadder.depth_tails}
bounds the joint low-cost or low-budget exception on each parity by $2^{-4t(s+1)}$ for $R t^D \cdot
12t(s+1)\le b$ in the stated dyadic size band. \nolinkurl{depth_randomized} gives advantage at most half that
bound for independent seeds with all budgets at most $s$. For $12R t^{D+1}\le b\le2^t$ put
$k=\left\lfloor\frac{b}{12R t^{D+1}}\right\rfloor$. Then \nolinkurl{cutoff_tails} takes $s=k-1$ and
\nolinkurl{rejected_cost} gives $k<c+r$ for a rejected table of cost $c$ whose budget is at most $r$ below any
ladder budget. The external input \nolinkurl{Multi.DepthLadder.Saving} is the leaf bound from Rossman
\cite{rossman}: for $D\ge1$, $b\ge4$, $t\ge1$, a depth-$(D+1)$ formula of at most $2^t$ nodes has an
equivalent tree with at most $20 \cdot 2^{(1-p)b}$ leaves for some $p\ge\frac{c}{t^D}$, with $c>0$.
\nolinkurl{Saving.decay} derives \nolinkurl{DepthDecay} and \nolinkurl{Saving.events} proves the bound for a
collection of strings. The adaptive results use no such hypothesis.

\nolinkurl{Multi.LadderRounding.randomized_small_budgets} proves the $\frac{1}{2}+o(1)$ success bound on
uniform switches. It allows seed-dependent adaptive queries and either a fixed threshold or binary budget
bits. The maximum budget over seeds and inputs must be $o\left(\frac{b}{p \log n}\right)$. Under the
deterministic hypotheses above \nolinkurl{Multi.ReductionRows.deterministic} gives both cost and budget above
$\left\lfloor\frac{b}{1536 p \log_2 n}\right\rfloor$ on at least half the even strings for all sufficiently
large sizes. \nolinkurl{Multi.OracleReplay.no_level_reduction} rules out the stated small shared circuits with
common or narrow-range budgets.

For polynomial-time printers correct on the dyadic ladders, \nolinkurl{Multi.Hard.Printed.adaptive} and
\nolinkurl{depth} give a language in $\mathrm{E}$ with exponential circuit lower bounds at every sufficiently
large length for a common budget. Only \nolinkurl{depth} requires \nolinkurl{Saving}. With a framed table and
binary budget, \nolinkurl{paths} assumes a polynomial-time printer for query literals along legal budget
paths. \nolinkurl{logarithmic} instead assumes at most logarithmically many queries per budget bit, with no
tree descriptions. \nolinkurl{Multi.Hard.Numeric.joint_no_list} also gives a polynomial-time printer for the
selected hard table at every sufficiently large dyadic size. These are conditional implications, not lower
bounds for unrestricted reductions.

\section{Executing the reduction and verifier}\label{sec:execution}

\textbf{Programs.} We first write the reduction and verifier as finite expressions using constants, indexed
reads, arithmetic, comparisons, Boolean operations and two bounded loops. One loop counts successful tests.
The other appends one word at a time to a table. Its body can read the iteration index and earlier entries. A
bound fixed before the loop clips each new entry.

\textbf{Time bound.} For polynomially bounded input words, induction on the expression bounds the result and
step count by polynomials. In a loop of length at most $p$, the index is bounded by $p$ and stored words by
the cap. The induction hypothesis thus gives a single polynomial bound $q$ for every body invocation.
Including updates and exit, the scan costs at most $1+p(q+2)$ steps. The bound on a stored word does not grow
with the number of iterations.

\nolinkurl{BitCost.lean} bounds the sum of the binary lengths of operands, addresses and results, and even the
sum of their unary lengths. The shift $\min(2^a,b)$ need not form $2^a$: double at most $a$ times, clipping at
$b$ after each doubling.

\textbf{Writer.} The source machine's transition table is fixed in the program. From the input word the writer
decodes tableau vertices and tests both orientations of each pair for conflicts. It stores the successive
greedy word ranks. Counting eligible supports in lexicographic order identifies each output column. The writer
scans masks for auxiliary columns and pairs $i<j$ for edges, never subsets of the vertex set. The guard is the
high row bit. The writer computes the length and emits each bit in turn.

\textbf{Verifier.} The program reads the three unary fields and checks the separators, $m \ge 1$ and the exact
payload length $m \cdot 2^d$. Every string passing these checks re-encodes from its decoded columns. The
certificate lists gate columns in reverse order and takes at most $z^2$ bits for instance length $z$. The
verifier rejects partial columns and more than $s$ gates, then applies the circuit test of
Section~\ref{sec:determinism}.

\textbf{One-tape simulation.} Lean compiles words to unary strings and tables to sequences of delimited words.
Each fixed program needs only finitely many tracks. A stack push or pop shifts one track by one cell. A finite
control selects a local update, and a single head sweeps the active prefix and returns. After $t$ updates on
an input of length $N$, at most $N+t$ cells are active. Writing $u=N+t$, the simulation takes at most
$u(2u+3)+1$ moves. \nolinkurl{TM.writer_simulation} proves equality of the output at every position, including
blanks beyond the end.

\textbf{Equivalence.} A nondeterministic machine guesses a certificate and runs the compiled verifier with its
length check. Every accepting run yields a valid guess, and a short accepting guess gives a run within the
polynomial clock. Conversely, for any polynomial-clock machine, compose its reduction with the verifier:
compute each requested input bit of the verifier by the writer and check the certificate bound against the
actual output length. This proves \nolinkurl{Multi.word_np_iff} without assuming the equivalence in the
reduction.

\refstepcounter{section}
\renewcommand{\refname}
\end{document}